\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage[letterpaper,margin=1in,headheight=14pt,headsep=15pt,footskip=27pt]{geometry}
\usepackage{enumitem,needspace,tikz,xcolor}
\usetikzlibrary{arrows.meta,calc}
\definecolor{link}{RGB}{20,65,111}
\definecolor{neg}{RGB}{143,42,24}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
  pdftitle={Classical Verification of Quantum Computation in the Random Oracle Model},
  pdfauthor={Astra 6.3},pdfsubject={Prompted by Dakshita Khurana and Kabir Tomer}]{hyperref}
\usepackage{bookmark}
\setlist{topsep=.45em,itemsep=.22em,parsep=0pt,leftmargin=1.9em}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathsf H}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\negl}{\operatorname{negl}}
\newcommand{\QMA}{\mathsf{QMA}}
\newcommand{\BQP}{\mathsf{BQP}}
\newcommand{\Dec}{\mathsf{Dec}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cR}{\mathcal R}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\newcommand{\papername}{Classical Verification of Quantum Computation\\[5pt]in the Random Oracle Model}

\date{}

\begin{document}
\hypersetup{pageanchor=false}
\begin{titlepage}
\pdfbookmark[0]{Title and abstract}{title}
\vspace*{0.52in}
\begin{center}
{\fontsize{15.2}{19}\selectfont\bfseries\papername\par}
\vspace{1.9em}
{\large Astra 6.3\par}
\vspace{.45em}
Prompted by Kabir Tomer and Dakshita Khurana\par
\makeatletter
\ifx\@date\@empty\else
  \vspace{1.5em}
  \@date\par
\fi
\makeatother
\end{center}
\vspace{1.45em}
\begin{center}
\textbf{Abstract}
\end{center}
\begingroup
\setlength{\parskip}{.5em}
\noindent
We give a one-message, publicly verifiable argument for $\BQP$ in
the quantum random oracle model. A quantum polynomial-time prover
publishes an answer and a classical certificate. Anyone can check the
certificate in deterministic polynomial time using classical queries
to the same oracle.
Soundness holds against a prover that chooses the instance and answer
after making polynomially many quantum queries, even with unbounded
computation between queries. The argument uses no additional hardness
assumption. It extends to $\QMA$ when the honest prover receives
polynomially many copies of an accepting witness.
We also give a publicly verifiable non-interactive zero-knowledge
argument for $\QMA$. Its classical simulator programs the oracle at
the addresses read from the codeword. The real and simulated views
are statistically close even for a quantum observer making
polynomially many queries.

The certificate is a codeword. At each coordinate $(a,b)$ the verifier
reads one bit from each of three independent random functions at
$a$, $b$, and $a+b$, respectively. It checks the concatenation of
these bits for membership in a set determined by the claim. In the
Fourier basis, the cost of selecting a subset of the three addresses
is the linear rank of the corresponding forms. In particular, selecting
all three costs only two. This dependence introduces a negative edge
in a graph on bit strings. By choosing the allowed vertices, we can
encode an arbitrary quantum verification circuit.

The honest prover converts a low-energy state into a codeword by
coherently decoding Fourier errors. For soundness we track the
amplitude that a query can move across a rank threshold in the
Fourier representation of the oracle. A single code supports both
arguments. It decodes random errors for each fixed pattern below the
threshold and bounds the number of codewords compatible with any
sparse collection of oracle addresses above it.
\par\endgroup
\vfill
\begin{center}
\emph{Research draft}
\end{center}
\end{titlepage}
\hypersetup{pageanchor=true}

\section{Introduction}\label{sec:intro}

A quantum computer claims that a circuit outputs one. Can it publish a
classical certificate that will convince anyone who checks it, even
someone who was absent when the computation took place? We ask this
question in a model in which the prover and all readers have access to
one public random function. The prover can query the function in
superposition. Each reader needs only ordinary classical lookups.

Two lines of work suggest different ways to approach the question.
Mahadev's protocol~\cite{Mah} lets a classical verifier check an
arbitrary efficient quantum computation under a lattice assumption.
The verifier uses secret information to interpret the prover's
messages. Yamakawa and Zhandry~\cite{YZ} give a search problem relative
to a random oracle whose solutions a quantum computer can find and
anyone can verify classically. The task tests whether the prover can solve the search problem. It
leaves open how to certify the answer to a computation of our choice.

Can we verify arbitrary computations by designing the right search
problem? The obstacle is a change in the adversary. In a proof of quantumness
it suffices to rule out an efficient \emph{classical} solver. Here a
dishonest prover can run the honest quantum algorithm, change its
input state, and make arbitrary further quantum queries. A useful
search problem must therefore change with the claim. On true claims
it should be easy for a quantum prover to solve. On false claims it
should be hard even for a quantum prover.

\subsection{Results}

Write $\HH:\{0,1\}^*\to\{0,1\}$ for a uniformly random Boolean function,
with independent bits at distinct addresses. A quantum query maps
$\ket{z,b}$ to $\ket{z,b\oplus\HH(z)}$. We count all queries to $\HH$,
including preprocessing. The dishonest prover can use arbitrary computation
between queries. Its strategy and initial advice, which may be quantum,
are fixed independently of $\HH$. This is the
quantum random oracle model (QROM)~\cite{BDF+} with query-bounded
soundness. We use $\lambda$ for the security parameter.

\begin{theorem}[Public verification of a classical output]\label{thm:public}
There are a quantum polynomial-time prover and a deterministic classical
polynomial-time verifier with the following properties.
\begin{enumerate}
\item For a fixed quantum circuit $D$ and classical input $w$, suppose
$\Pr[D(w)=y_*]\ge 2/3$. With probability $1-\negl(\lambda)$ the prover
sends a single classical message $(y_*,c)$ that the verifier accepts
given $1^\lambda,D,w$. The verifier makes only classical queries to $\HH$.
\item For every prover making polynomially many quantum queries, the
probability that it outputs $(D,w,y,c)$ such that the verifier accepts
and $\Pr[D(w)=y]\le 1/3$ is negligible. The prover may choose all four
strings after its queries.
\end{enumerate}
\end{theorem}

The output may be a polynomial-length string. For a decision problem
the same verifier certifies either value of the answer bit. There is
no setup beyond $\HH$ and no message from the verifier. A reader checks
a claim about the circuit's output distribution. The certificate says
nothing about which physical operations produced it.

\begin{theorem}[One-message argument for $\QMA$]\label{thm:main}
Every $\QMA$ promise problem has a one-message argument with the same
public verifier model and adaptive soundness against polynomially many
quantum queries. On a YES instance $x$, the honest quantum polynomial-time
prover succeeds with probability $1-\negl(\lambda)$ given polynomially
many independent copies of any witness accepted with probability at
least $2/3$ by the original verification circuit. No witness is needed
for $\BQP$.
\end{theorem}

All probabilities include the choice of $\HH$. For completeness the
input and witness are initially fixed independently of $\HH$.
Section~\ref{sec:extensions} removes this restriction by adding a random
string to the same message. Theorems~\ref{thm:public} and~\ref{thm:main}
use ordinary circuits without oracle gates. Section~\ref{sec:oracle}
allows a computation to query a domain separate from that used for
verification. We use explicit descriptions over a fixed finite universal
gate set with efficiently computable entries. Honest time and communication are polynomial in
$|x|$ and $\lambda$, with large degrees. We assume an ideal oracle
throughout.

\paragraph{Zero knowledge.}
The verifier can read out a string of graph vertices from the certificate.
For $\QMA$ these vertices could reveal information about the witness.
In Section~\ref{sec:nizk} we change the graph so that a classical
algorithm can sample this entire string given only the instance.
Theorem~\ref{thm:nizk} gives a publicly verifiable non-interactive
zero-knowledge argument in the programmable QROM. The simulator
handles polynomially many adaptively chosen statements.

\paragraph{From membership to outputs.}
For Theorem~\ref{thm:public}, form the statement $x=(D,w,y)$ with a
witness-free circuit that accepts exactly when $D(w)$ returns $y$.
The prover obtains $y_*$ by repeating $D(w)$ on fresh registers and
taking a strict majority of whole output strings, aborting if none exists.
With $2(\lambda+|D|+|w|)+1$ trials the failure probability is exponentially
small by Hoeffding's inequality~\cite{Hoeffding}. The prover then starts
the membership protocol for $x$ from scratch. A claimed string of
probability at most $1/3$ gives a NO instance. The adaptive soundness
in Theorem~\ref{thm:main} allows the prover to choose that string.

\paragraph{Why an argument is possible.}
In a one-message protocol with a deterministic classical verifier and
no public randomness, a nonuniform prover could hardwire a single false
claim and an accepting certificate at each length where such a pair
exists. Soundness would therefore require ordinary NP certificates up
to finitely many exceptions. In our construction even a fixed NO claim
typically has accepting certificates. We prove this in
Section~\ref{sec:limits}. The oracle determines which certificates
work after the adversary's advice has been fixed. Soundness bounds the
queries needed to \emph{find} one.

\subsection{Relation to prior work}\label{sec:related}

\paragraph{Classical verification.}
Mahadev~\cite{Mah} introduced interactive classical verification based
on the quantum hardness of learning with errors (LWE).
Alagic, Childs, Grilo and Hung~\cite{ACGH} move a verifier message to
an offline phase and use Fiat--Shamir in the QROM.
Chia, Chung and Yamakawa~\cite{CCY} give a two-message protocol in
the QROM via parallel repetition and Fiat--Shamir.
Our protocol uses the oracle directly to define the verifier's
predicate. It requires neither LWE nor a verifier-generated key.

Bartusek and Malavolta~\cite{BM} obtain publicly verifiable
noninteractive arguments for $\QMA$ using witness encryption and
obfuscation in a reference-string model. Gheorghiu, Gupte,
Havl\'i\v{c}ek and Liu~\cite{GGHL} obtain public verification for
$\BQP$ with circuit-dependent preprocessing under quantum circuit
obfuscation and post-quantum one-way functions.
Chiesa and Hu~\cite{CH} construct succinct arguments for $\QMA$ in
the QROM using quantum communication. Here the message is classical,
and we do not obtain succinctness. Kalai, Khurana and Raizes~\cite{KKR}
achieve single-copy, witness-preserving verification under LWE.
Our prover consumes multiple copies in the amplification step.
A single unknown witness remains an open case for this construction.

\paragraph{Zero knowledge for $\QMA$.}
Coladangelo, Vidick and Zhang~\cite{CVZ} give a non-interactive argument
with quantum preprocessing under LWE. The classical construction
of Alagic et al.~\cite{ACGH} uses an offline setup and circuit-private
homomorphic encryption. Bartusek, Jawale, Raizes and Tomer~\cite{BJRT}
give a publicly verifiable argument of quantum knowledge with a uniform
reference string under an obfuscation heuristic. Our simulation uses
a programmable random oracle. We make no extraction claim.

\paragraph{Codeword search.}
The prover builds on the Fourier decoding algorithm of Yamakawa and
Zhandry~\cite{YZ} and decoded quantum interferometry~\cite{DQI}.
The analysis of the dishonest prover uses the Fourier representation
of random oracle queries~\cite{Zha}. Related work uses codeword search to
certify randomness against quantum provers~\cite{CKM+}.

Ragavan and Shutty~\cite{RS} relate Fourier Hamming weight for
global constraints to the probability of leaving a set after resampling
a coordinate. Here a rank cost governs both the honest decoder and
the lower bound against quantum search.

\section{Overview of the proof}\label{sec:overview}

\subsection{Three lookups per coordinate}

For a claim $x$, the verifier constructs an efficiently decidable set
$\cA\subseteq\{0,1\}^{3n}$ and a linear code $C\subseteq(\Sigma^2)^n$,
where $\Sigma$ is a vector space of characteristic two. The prover sends
one word $c=((a_i,b_i))_{i=1}^n$. The verifier checks membership in $C$
and reads
\begin{equation}\label{eq:lookups}
 h_i(a_i,b_i)=
 \big(\HH_{i1}(a_i),\,\HH_{i2}(b_i),\,\HH_{i3}(a_i+b_i)\big).
\end{equation}
It accepts if the concatenation $h(c)$ belongs to $\cA$. There are
$3n$ independent Boolean tables, obtained by giving their addresses
distinct prefixes in $\HH$. A separate prefix supplies the coins for
sampling the code. Nothing is secret.

For a fixed $c$ the three bits at a coordinate are uniformly random.
Why use $a_i+b_i$ at all? The dependence becomes visible when we compare
\emph{two} candidate words. Suppose we know the addresses of the first
two lookups. This already specifies the third address. Thus learning the
third address imposes no new linear constraint. The value stored at that
address is still an independent bit.

A label $v\in\{0,1\}^3$ selects the lookups in its support. Define
$r(v)$ to be the rank of the selected linear forms $a,b,a+b$. A
label of weight two and the label $111$ both have rank two. This
distinction between rank and weight has two consequences.

\begin{enumerate}
\item A phase $(-1)^{v\cdot h_i(a,b)}$ on a uniform pair of addresses
has Fourier frequencies in a space of size $|\Sigma|^{r(v)}$.
Averaged over the tables, its squared Fourier amplitudes are uniform
on this space. This is the error distribution the prover must decode.
\item In the Fourier basis each query toggles at most one address on
each computational branch. For any candidate $c$ this changes the rank
of its selected lookups by at most one. A query that crosses a
threshold in rank must therefore stay close to the threshold.
\end{enumerate}

\subsection{How a classical predicate encodes a quantum computation}

Let $H$ denote the single-qubit Hadamard matrix. Measuring three qubits
in the Hadamard basis and charging their rank has expectation given by
the operator
\begin{equation}\label{eq:rank}
 \cR=H^{\otimes 3}\operatorname{diag}(r) H^{\otimes 3}
   =\sum_{j=1}^3\frac{I-X_j}{2}-\prod_{j=1}^3\frac{I-X_j}{2}
   =\frac{11I-3\sum_j X_j-\sum_{j<k}X_jX_k+X_1X_2X_3}{8}.
\end{equation}
Here $X_j$ flips bit $j$. The product subtracts one precisely on
Fourier label $111$. With ordinary Hamming weight all off-diagonal
entries are nonpositive. The subtraction makes the coefficient of
$X_1X_2X_3$ positive.

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.49\linewidth}
\centering
\begin{tabular}{@{}lcc@{}}
\toprule
Selection & Weight & Rank\\\midrule
$000$ & 0 & 0\\
$100,010,001$ & 1 & 1\\
$110,101,011$ & 2 & 2\\
$111$ & 3 & 2\\\bottomrule
\end{tabular}
\end{minipage}
\begin{minipage}[c]{.45\linewidth}
\centering
\begin{tikzpicture}[every node/.style={inner sep=3pt}]
\node (a) at (0,0) {$000$};
\node (b) at (3.5,0) {$111$};
\node (c) at (1.75,1.6) {$110$};
\draw[thick] (a) -- node[above left] {$+1$} (c) -- node[above right] {$+3$} (b);
\draw[very thick,neg] (a) -- node[below,neg] {$-1$} (b);
\end{tikzpicture}
\end{minipage}
\caption{The labels on the left are in the Hadamard basis. On the
right, three computational basis strings induce a triangle in
$11I-8\cR$. The product of its edge signs is negative. Changing
the sign of any basis vector flips two incident signs and preserves
this product.}\label{fig:sign}
\end{figure}

To use this sign, take many disjoint triples and restrict their basis
strings to a set $A$. Two allowed strings are adjacent if they differ
on exactly one triple. The adjacency has weights $3,1,-1$ according
to whether one, two or three bits change there. By choosing $A$, we
can arrange that the low-energy states describe an accepting computation.

The reduction has three steps. A circuit history Hamiltonian gives a
sum of signed permutation matrices after a change to real coordinates
and rounding. Regard each permutation as a matching between two copies
of the basis. Next, replace each matching edge by a path of allowed
strings. A triple recording the matching also encodes the edge sign
as the product of the signs along that path. Finally, attach leaves to
the internal vertices. Their number is chosen so that minimizing over
their amplitudes gives precisely a sum of squared differences along the
paths. Linear interpolation between the endpoints preserves the
inverse-polynomial gap and can be prepared coherently from a history
state. Membership in $A$ can be checked by reconstructing one edge.
The full graph can be exponentially large.

\subsection{One threshold for search and verification}

Let $K$ be the average of $\cR$ over a block of $m_0$ triples. The
reduction gives thresholds $a<b$. In the YES case we can prepare a state
supported on $A$ with expected $K$ at most $a$. In the NO case
\emph{every} state supported on $A$ has expected $K$ at least $b$.
We take $p$ blocks and set $\cA=A^p$. Concentration separates the two
cases in terms of \emph{total} Fourier rank. Below a threshold $t_-$
the honest state has almost all its mass. In the NO case, even below
a larger threshold $t_+$, the entire Fourier subspace has exponentially
small overlap with $\cA$. The NO bound holds for entangled states.

\paragraph{Completeness.}
For an allowed state $\sum_z\ket z\ket{\psi_z}$, the desired output
has amplitude proportional to $\ket{\psi_{h(c)}}$ at codeword $c$.
On the space of all address tuples one can create these amplitudes by
a Fourier expansion in the label $u$. Directly projecting onto the code
would then cost exponentially much. Instead, transform the addresses
to frequencies $e$, compute the syndrome $Ge$, erase $e$ using a decoder,
and Fourier transform the syndrome. This last transform sums the
amplitudes of errors of the same syndrome and restricts the output to
the code.

There is a subtlety. The labels $110$ and $111$ give the same error
space, so even perfect decoding of $e$ need not recover $u$. If the
label is left behind, terms with different labels cannot interfere.
We erase it before computing the syndrome. The eight local phase
states are almost orthogonal on average, which permits the erasure.
A second-moment identity then controls the effect of all decoding
errors, even errors with colliding syndromes.

\paragraph{Soundness.}
A $q$-query algorithm can put the oracle into a superposition of
Fourier descriptions, each supported on at most $q$ addresses.
At low rank, the small overlap just proved bounds the amplitude
of passing the test. At high rank, there might already be enough
addresses to pass. We charge the increase in accepting amplitude
to queries that cross into or out of the high-rank region. At a
crossing the small-overlap bound still applies. A list-recovery
bound on the code limits the number of words to which we charge
a single sparse description. Concretely, let $L$ be the number
of words allowed by list recovery and $\alpha$ the operator norm of
the overlap between the accepting and low-rank subspaces. We show
that the success probability on a good code is at most
\[
                   (1+2q\sqrt L)^2\alpha^2 .
\]
The parameters make $\alpha$ small enough to absorb the list size.
The estimate avoids a union bound over all codewords.

\paragraph{Why the same code works.}
The two demands on the code have different quantifiers. Decoding
only needs to work for a random error from a \emph{fixed} space
chosen independently of the code. List recovery must work for
\emph{every} collection of address lists chosen after seeing the code.
Randomly routing packets distributes a fixed low-rank pattern thinly
at all inner blocks. Every high-rank pattern fills almost all inner
blocks. On the decoding side, independent columns reveal the unknown
error space by their span. On the list side, we project all columns
to a single folded Reed--Solomon word and bound the list by polynomial
interpolation.

\paragraph{Organization.}
Section~\ref{sec:protocol} states the two construction lemmas and
specifies the verifier. Sections~\ref{sec:sound} and~\ref{sec:honest}
prove soundness and completeness from those lemmas.
Sections~\ref{sec:code} and~\ref{sec:graph} prove the lemmas independently.
Section~\ref{sec:extensions} gives extensions and limitations.
Section~\ref{sec:nizk} constructs the zero-knowledge argument.

\section{The verification protocol}\label{sec:protocol}

We now specify the argument for a $\QMA$ promise problem. The input
$x$ determines a polynomial-size unitary verification circuit $V_x$
followed by a single output measurement. On YES inputs there is a
witness accepted with probability at least $2/3$. On NO inputs every
witness is accepted with probability at most $1/3$. The following
two lemmas isolate the circuit and coding parts of the construction.

\subsection{An energy test on triples}

For a set $A$ of computational basis strings let $P_A$ denote the
orthogonal projector onto their span. A state is supported on $A$ if
measuring its designated register in the computational basis always
yields a member of $A$. For $m_0$ triples put
$K=m_0^{-1}\sum_{i=1}^{m_0}\cR_i$, where $\cR_i$ is the operator
in~\eqref{eq:rank} on the $i$th triple. We have $0\preceq K\preceq 2I$.

\begin{lemma}[Encoding a circuit]\label{lem:graph}
From $V_x$ one can compute, in classical polynomial time, $m_0\ge1$,
a membership circuit for $A\subseteq\{0,1\}^{3m_0}$, and rational
$1\le a<b\le1.6$ with $b-a$ inverse polynomial or larger.
\begin{enumerate}
\item On YES inputs, from any witness accepted with probability at
least $2/3$, a quantum polynomial-time procedure succeeds with
probability at least $1/20$, announces success, and on success
produces a state supported on $A$ of expected energy at most $a$.
\item On NO inputs, $P_A K P_A\succeq bP_A$.
\end{enumerate}
The preparation may retain auxiliary registers. The membership
circuit and preparation are independent of the random oracle.
\end{lemma}

The proof is in Section~\ref{sec:graph}. Take $R=(a+b)/2$ and
$\delta=(b-a)/8$, so $a=R-4\delta$ and $b=R+4\delta$. The following parameters let us compare all error terms explicitly.
\begin{equation}\label{eq:params}
\begin{gathered}
 M=10^4+\lambda+|x|+m_0+\lceil1000/\delta\rceil,\qquad
 p=M^{27},\qquad n=m_0p,\qquad \cA=A^p,\\
 t_-=\lfloor(R-\delta)n\rfloor,\qquad t_+=\lceil(R+\delta)n\rceil .
\end{gathered}
\end{equation}
A string of $3n$ bits consists of $p$ blocks of $m_0$ triples each.
For a label $u=(u_1,\ldots,u_n)$ write $r(u)=\sum_i r(u_i)$ and
let $Q_{\le t}$ be the projector onto the span of
$H^{\otimes 3n}\ket u$ with $r(u)\le t$.

\begin{lemma}[Amplification]\label{lem:amplify}
A product of $p$ successful, independently prepared YES states lies
in the range of $P_{\cA}$ and gives rank above $t_-$ in the Hadamard
basis with probability at most $\exp(-\Omega(p\delta^2))$. On a NO input,
\begin{equation}\label{eq:overlap}
 \alpha^2:=\|P_{\cA}Q_{\le t_+}\|^2\le\exp(-\Omega(p\delta^2)).
\end{equation}
\end{lemma}
\begin{proof}
On YES, divide the rank of each block by $m_0$. The results are
independent random variables in $[0,2]$ with means at most $R-4\delta$.
Apply Hoeffding's inequality~\cite{Hoeffding}.

For NO we need an operator bound because the prover can entangle
the blocks. For $z>0$, diagonalizing in the Hadamard basis gives
\[
 Q_{\le t_+}\preceq e^{zt_+/m_0}(e^{-zK})^{\otimes p}.
\]
Since $e^{-y}\le1-y+y^2/2$ for $y\ge0$ and $K\preceq2I$,
$P_A e^{-zK}P_A\preceq (1-zb+2z^2)P_A$.
Sandwich the displayed inequality by $P_{\cA}=P_A^{\otimes p}$.
The norm of the left side is $\alpha^2$. The right side has norm
at most $\exp(p[z(t_+/n-b)+2z^2])$. Now $t_+/n-b\le-3\delta+1/n$
and $1/n\le\delta$. Take $z=\delta/2$.
\end{proof}

\subsection{A code for three dependent addresses}

Write $Y=\Sigma^2$ and regard $\ell_1,\ell_2,\ell_3$ as the row
vectors $(1,0),(0,1),(1,1)$. Thus $\ell_j(y)$ is the address in table
$j$ at the symbol $y=(a,b)$. For a label $v$ on one triple define
\[
 S_v=\left\{\sum_{j:v_j=1}\ell_j^{\mathsf T}z_j:z_j\in\Sigma\right\}
 \subseteq Y,\qquad S_u=\prod_{i=1}^n S_{u_i}.
\]
For example, $S_{001}=\{(z,z):z\in\Sigma\}$ and
$S_{110}=S_{111}=Y$. In general $|S_u|=|\Sigma|^{r(u)}$.

Let $C\subseteq Y^n$ be a linear code over the field underlying
$\Sigma$, with full-row-rank generator $G$. We encode $z$ as $G^{\mathsf T}z$ and call $Ge$ the
syndrome of $e$. In the construction this notation applies the same
matrix separately to each column. Define the rank of the hits of $c$
on lists $\mathcal D=(D_{ij})$ by
\[
 r_{\mathcal D}(c)=\sum_{i=1}^n
 \min\bigl(2,\bigl|\{j:\ell_j(c_i)\in D_{ij}\}\bigr|\bigr).
\]

\begin{lemma}[The two coding properties]\label{lem:code}
There is a polynomial-time sampler returning such a code or a failure
symbol, with failure probability $\exp(-\Omega(M^2))$. The alphabet is
a vector space over a binary extension field, with polynomial bit length
and $|\Sigma|\ge 2^{M^{16}}$. Put $\ell=2^{M^2}$ and $L=2^{M^{24}}$.
\begin{enumerate}
\item \emph{List recovery.} The probability of returning a code
violating the following property is at most $\exp(-\Omega(M^{16}))$.
For all lists $D_{ij}\subseteq\Sigma$ of size at most $\ell$,
at most $L$ codewords satisfy $r_{\mathcal D}(c)\ge t_+$.
\item \emph{Decoding.} There is a deterministic polynomial-time decoder
$\Dec_G$. For each fixed $u$ with $r(u)\le t_-$, given a successful
sample and an independent uniform $e$ in the corresponding $S_u$,
\[
 \Pr_{G,e}\big[\Dec_G(Ge)\ne e\big]\le\exp(-\Omega(M^2)).
\]
The bound is uniform over the fixed choices of $u$. The decoder gets
only the code description and the syndrome.
\end{enumerate}
\end{lemma}

Section~\ref{sec:code} proves the lemma. Note the order of quantifiers.
The lists may depend on the code. The error label in the decoding
claim is fixed before the code is sampled. This is enough because the
initial state of the honest prover depends only on $V_x$ and the witness.

\subsection{Public algorithms}\label{sec:verify}

Use a prefix-free encoding of $(1^\lambda,x)$ and distinct tags for
the sampler's random tape and the $3n$ lookups. A tape bit includes
its index, and a lookup includes $(i,j)$ and its argument. These
strings always identify disjoint domains. We use $\HH_{ij}$ for
the tables at the current statement and suppress the common prefix.

\begin{center}
\begin{minipage}{.96\linewidth}
\hrule\vspace{6pt}
\textbf{Verifier on input $(1^\lambda,x,c)$}
\begin{enumerate}
\item Compute $A,a,b,m_0$ and the parameters in~\eqref{eq:params}.
Regenerate $G$ from the public tape. Reject on sampler failure,
malformed encodings or incorrect lengths.
\item Check $c\in C$ by linear algebra. For each $c_i=(a_i,b_i)$ read
the three bits in~\eqref{eq:lookups}.
\item Group the resulting $3n$ bits into $p$ consecutive blocks of
$3m_0$ bits. Accept if every block passes the membership test for $A$.
\end{enumerate}
\vspace{2pt}\hrule
\end{minipage}
\end{center}

Equivalently, the acceptance predicate is $c\in C$ and $h(c)\in\cA$.
The prover uses the same public tape. It prepares $p$ successful
states of Lemma~\ref{lem:graph}, transforms their superposition into
a superposition of codewords as detailed in Section~\ref{sec:honest},
and measures a single $c$. The only message for membership is $c$.
For an output claim the prover sends $(y,c)$ and the verifier uses
$x=(D,w,y)$, so changing the claimed answer also changes the tables.

\section{Soundness against quantum provers}\label{sec:sound}

First fix a NO statement and any public tape for which the verifier
obtains a code satisfying list recovery. Give the entire tape to the
prover for free. Fix all oracle values outside the selected tables.
They are independent of the tables, so the prover can simulate queries
there by operations independent of the selected tables. A query in
superposition over domains still costs only one query to the selected
tables. In the inactive branches one can use an answer register in
$\ket{+}$, which is invariant under XOR.

\begin{proposition}[A fixed set of tables]\label{prop:bound}
For $q\le\ell$, the probability of returning an accepting word is at most
\[
 \left(1+2q\sqrt L\right)^2\alpha^2,
 \qquad \alpha=\|P_{\cA}Q_{\le t_+}\|.
\]
The bound also holds for the joint event that the prover outputs this
particular statement and an accepting word.
\end{proposition}

\begin{proof}
Purify the tables by initializing a register to the uniform superposition
of all Boolean tables. All oracle operations are controlled by this
register in the computational basis. The final test is diagonal in that
basis, so the resulting probability is the average over the random tables.
In the Hadamard basis a table state is indexed by a set $\mathcal D$ of
addresses, equivalently one list $D_{ij}$ per table. Initially all lists
are empty. In the Fourier basis of the answer bit, an oracle query $U$
either does nothing to $\mathcal D$ or toggles one address~\cite{Zha}.
After $q$ queries every basis component has total list size at most $q$.

\paragraph{Two projections for a fixed word.}
For $c\in C$, let $P_c$ be the computational basis test for
$h(c)\in\cA$ on the table register. Let $B_c$ be the Fourier basis
test for $r_{\mathcal D}(c)\ge t_+$. In general these projections do
not commute. We use them in the order $P_cB_c$, testing rank first.
The two estimates we need are
\begin{align}
 \sum_{c\in C} B_c&\preceq L I
    &&\text{on databases of size at most }\ell,\label{eq:list}\\
 \|P_c(I-B_c)\|&\le\alpha,\qquad
 \|P_c[B_c,U]\psi\|\le\alpha\|[B_c,U]\psi\|.&&\label{eq:cross}
\end{align}
The first follows by looking at each Fourier basis vector and applying
list recovery. For the second, isolate the $3n$ bits queried in the
classical check of $c$. Their tags make them distinct. On these bits
$P_c$ is precisely $P_{\cA}$, and $I-B_c$ restricts the Hadamard label
to rank below $t_+$. A single toggle changes rank by at most one.
The commutator $[B_c,U]=B_cU-UB_c$ vanishes on all transitions except
those crossing the threshold. Its range therefore has rank $t_+-1$
or $t_+$. Both lie in the range of $Q_{\le t_+}$, which proves
\eqref{eq:cross}. All other registers are spectators.

\paragraph{Accumulation over queries.}
Define
\[
 \Phi(\psi)=\left(\sum_{c\in C}\|P_c B_c\psi\|^2\right)^{1/2}.
\]
This quantity is initially zero and unchanged by operations on the
prover's registers. Since $U$ commutes with $P_c$,
$P_cB_cU=UP_cB_c+P_c[B_c,U]$. The triangle inequality in the
direct sum over $c$ gives
\[
 \Phi(U\psi)\le\Phi(\psi)+
 \alpha\left(\sum_c\|[B_c,U]\psi\|^2\right)^{1/2}
 \le\Phi(\psi)+2\alpha\sqrt L .
\]
Indeed, $\sum_c\|B_c U\psi\|^2\le L$ and
$\sum_c\|U B_c\psi\|^2\le L$ by~\eqref{eq:list}, applied respectively
to $U\psi$ and $\psi$. Each has norm one and is supported on databases
of size at most $\ell$ at every step in question.

\paragraph{Selecting the reported word.}
Defer measurements and let $F_c$ be the mutually orthogonal output
projectors for reporting $c$, optionally with the fixed statement.
They act only on prover registers. Split each $P_cF_c\psi$ by inserting
$B_c+(I-B_c)$. For the final state,
\[
 \left(\sum_c\|P_cF_c\psi\|^2\right)^{1/2}
 \le \Phi(\psi)+\alpha\left(\sum_c\|F_c\psi\|^2\right)^{1/2}
 \le (2q\sqrt L+1)\alpha .
\]
This proves the claim. In particular the final choice of certificate
costs no factor of $|C|$.
\end{proof}

\subsection{Adaptive choice of the statement}\label{sec:adaptive}
\begin{proposition}\label{prop:adaptive}
For $q\le 2^{\lambda^2}$ quantum oracle queries, the probability of
outputting any NO instance and an accepted proof is at most
$\exp(-\Omega(\lambda^{16}))$. The same bound holds if the verifier
also accepts a string $s\in\{0,1\}^{\lambda+|x|}$ as part of the
message and uses $(1^\lambda,x,s)$ to index both tape and tables.
\end{proposition}
\begin{proof}
Fix a possible $x$ and, if present, $s$. We bound the joint probability
of outputting this choice and passing. Conditioning on its having been
chosen could bias the tables. Proposition~\ref{prop:bound} instead
includes the choice in the output projectors.

Detected sampling failures reject. The probability of returning a
code failing list recovery is $\exp(-\Omega(M^{16}))$ by
Lemma~\ref{lem:code}. On the remaining tapes, $q\le 2^{M^2}$
and $p\delta^2\ge M^{25}$. Lemma~\ref{lem:amplify} and
Proposition~\ref{prop:bound} give
\[
 (1+2q\,2^{M^{24}/2})^2 \exp(-\Omega(M^{25}))
 \le \exp(-\Omega(M^{25})).
\]
Since $M\ge\lambda+|x|$, summing joint probabilities over all choices
costs at most
\[
 \sum_{j\ge0}2^{\lambda+2j}\exp(-\Omega((\lambda+j)^{16}))
 =\exp(-\Omega(\lambda^{16})).
\]
The constants are uniform in the descriptions. Without the optional
string the number of choices at length $j$ is just $2^j$.
\end{proof}

This proof permits quantum superpositions of queries to different
statements. A polynomial list of reported certificates can be handled
by a union bound over its positions.

\section{The honest prover}\label{sec:honest}

Make $40p$ independent attempts at the preparation in
Lemma~\ref{lem:graph} using fresh copies of the witness. Keep the
first $p$ successes. The expected number of successes is at least
$2p$, so the probability of too few is at most $e^{-p/4}$ by the
multiplicative Chernoff bound. Conditional on the success flags the
retained states are independent, and their preparation uses neither
the public tape nor the tables. Purify them as needed and write
\[
 \ket\psi=\sum_{z\in\mathcal A}\ket z\ket{\psi_z},\qquad
 (H^{\otimes 3n}\otimes I)\ket\psi=\sum_u\ket u\ket{a_u}.
\]
The coefficient vectors can include arbitrary untouched registers.
Lemma~\ref{lem:amplify} bounds $\sum_{r(u)>t_-}\|a_u\|^2$.
We now turn this state into a classical codeword. The procedure
generalizes the Fourier decoding step in~\cite{YZ,DQI}.

\subsection{The ideal computation}

Use $\F_Q$ for the field underlying the code. On every vector space
of field entries write $\chi_e(y)=(-1)^{\operatorname{Tr}_{\F_Q/\F_2}(e\cdot y)}$,
summing over all entries in the dot product. Its normalized Fourier
transform is unitary and self-inverse. On the syndrome space use the
same pairing, so $\chi_z(Ge)=\chi_{G^{\mathsf T}z}(e)$.

The computation has three steps.
\begin{enumerate}
\item Apply the Hadamard transform to the label register. For each
coordinate, replace its three-bit label $v$ by a uniform address
pair $y$ with phase $(-1)^{v\cdot h_i(y)}$, coherently erasing $v$.
\item Fourier transform the address pairs to an error $e$.
Compute $Ge$ and subtract $\Dec_G(Ge)$ from $e$. Ideally only the
syndrome remains.
\item Fourier transform the syndrome and encode the result as a
codeword. Measure the codeword and send it.
\end{enumerate}
If both erasures were exact, the output before measurement would be
\begin{equation}\label{eq:ideal}
 \ket{\xi}=\frac{2^{3n/2}}{\sqrt{|C|}}
          \sum_{c\in C}\ket c\ket{\psi_{h(c)}} .
\end{equation}
Every word in its support passes the check. The ideal maps need not
be isometries, so we will compare them with physical operations in
an order that never applies a nonisometry to an existing error.

\subsection{Erasing a label before decoding}
Put $D=|Y|$, and let $h_i(y)$ denote the three bits
looked up at $y\in Y$. For each triple label $v$ prepare
\[
 \ket{g_{i,v}}=D^{-1/2}\sum_{y\in Y}(-1)^{v\cdot h_i(y)}\ket y .
\]
This uses a uniform register and controlled phase queries. We want
to replace $\ket v$ by $\ket{g_{i,v}}$ without retaining $v$.
For fixed tables these eight states need not be orthogonal. Nevertheless,
for $v\ne w$,
\begin{equation}\label{eq:gram}
 \E_{\HH}|\langle g_{i,v}|g_{i,w}\rangle|^2
 =|\Sigma|^{-r(v\oplus w)}\le |\Sigma|^{-1}.
\end{equation}
Indeed, in the double sum over $y,y'$ the signs cancel in expectation
unless the selected forms have equal values on $y,y'$. This imposes
$r(v\oplus w)$ independent equalities of symbols.

After controlled preparation, for each $w\in\{0,1\}^3$ in a fixed order,
XOR $w$ into the label register controlled on the address state lying
in $\ket{g_{i,w}}$. Implement this unitary by inverse preparation for
the fixed $w$, a zero test controlling the XOR, and preparation again.
For input label $v$, compare with a sequence in which only the $w=v$
operation is performed. This would give $\ket0\ket{g_{i,v}}$ exactly.
A telescoping bound costs at most
$2\sum_{w\ne v}|\langle g_{i,v}|g_{i,w}\rangle|$ in Euclidean norm.
Cauchy--Schwarz over the eight input labels and~\eqref{eq:gram} give
an $O(|\Sigma|^{-1/2})$ root-mean-square error, also for entangled
inputs independent of these tables.

The ideal local linear map $J_i:\ket v\mapsto
\ket0\ket{g_{i,v}}$ satisfies $\E J_i^\dagger J_i=I$ by cancellation
of independent signs. In the hybrid using ideal maps on the first
$i-1$ triples and physical maps after $i$, the input to step $i$
is independent of its tables and has expected squared norm one.
The triangle inequality in the space of random state vectors with
norm $(\E\|\cdot\|^2)^{1/2}$ therefore bounds the total error by
$O(n/\sqrt{|\Sigma|})$. Omitting zero registers, the ideal vector is
\[
 \sum_u\left(\bigotimes_{i=1}^n\ket{g_{i,u_i}}\right)\otimes\ket{a_u}.
\]
This argument avoids assuming a physical isometry between nonorthogonal states.

\subsection{The second moment of the Fourier error}
Apply the additive Fourier transform to the address registers. It is
efficient by a binary basis change and Hadamards. Write $b_u(e)$ for
the Fourier amplitude at $e\in Y^n$ of $\bigotimes_i\ket{g_{i,u_i}}$.
The following identity is the reason that the decoding guarantee of
Lemma~\ref{lem:code} suffices even for a coherent superposition of errors.
\begin{equation}\label{eq:moment}
 \E_{\HH} b_u(e)\overline{b_v(e')}
 ={\bf 1}_{u=v}{\bf 1}_{e=e'}\frac{{\bf 1}_{e\in S_u}}{|S_u|}.
\end{equation}
For one position the Fourier amplitude is
$D^{-1}\sum_y(-1)^{u_i\cdot h_i(y)}\chi_e(y)$,
where $\chi_e$ is the additive character at frequency $e$.
A label disagreement leaves an unpaired sign in one tagged table.
For matching labels the surviving terms have $y'=y+w$ with $w$
in the common kernel $N_i$ of the active forms. The local second
moment is therefore
\[
  D^{-2}\sum_{y\in Y}\chi_{e-e'}(y)
           \sum_{w\in N_i}\overline{\chi_{e'}(w)}
   =\ind_{e=e'}\ind_{e\in N_i^\perp}\frac{|N_i|}{D}.
\]
Here $e,e'$ are local frequencies. The annihilator $N_i^\perp$ is
the span of the transposed active forms, namely $S_{u_i}$, and
$|N_i|/D=1/|S_{u_i}|$. Independence across positions proves~\eqref{eq:moment}.

\subsection{Decoding and restriction to the code}
Compute the syndrome and erase the estimated error by the isometry
\[
 \ket e\longmapsto\ket{Ge}\ket{e-\Dec_G(Ge)} .
\]
Use a fixed default if the decoder fails. Coherent evaluation of the decoder
followed by uncomputation leaves the workspace clean.
The idealized step sends $\ket e$ to $\ket{Ge}\ket0$ for every $e$,
a generally nonisometric linear map. To compare them, first apply the
physical step to the earlier ideal vector. Conditional on the code,
\eqref{eq:moment} gives squared error in expectation at most
\[
 2\sum_u\|a_u\|^2
   \Pr_{e\ \mathrm{uniform\ on}\ S_u}[\Dec_G(Ge)\ne e].
\]
Indeed the two output basis vectors coincide for correct decoding
and have squared distance two otherwise. Even when syndromes collide,
all cross terms for distinct $(u,e)$ vanish in expectation. The physical
step also preserves the preceding erasure error in norm.
Averaging over codes, the last display is negligible by the low-rank
tail and the second coding property. The decoder has to recover $e$
alone. In particular the patterns $110$ and $111$ span the same space,
which is why the earlier erasure of $u$ is essential.

Finally apply the Fourier transform on the syndrome register and
encode its output by $G^{\mathsf T}$, obtaining a word $c\in C$.
The character at message $z$ on syndrome $Ge$ equals the character
at $c=G^{\mathsf T}z$ on $e$. Fourier inversion on $Y^n$ therefore
gives the ideal output vector
\begin{align*}
 &\frac1{\sqrt{|C|}}\sum_{c\in C}\ket c
             \sum_u (-1)^{u\cdot h(c)}\ket{a_u}\\
 &\hspace{28mm}=\frac{2^{3n/2}}{\sqrt{|C|}}
                 \sum_{c\in C}\ket c\ket{\psi_{h(c)}} .
\end{align*}
To see the normalization, the ideal local-product address amplitude at
$c$ before the first address transform is
$|Y|^{-n/2}\sum_u(-1)^{u\cdot h(c)}\ket{a_u}$.
The character sum in the final transform multiplies this by
$|Y|^{n/2}/\sqrt{|C|}$.
Here $\psi_z=0$ off $\mathcal A$. This vector is supported on
accepting words for each choice of tables. It need not have norm one
for each choice. Its mean squared norm is one, since $h(c)$
is uniform for each fixed $c$. No independence between different
codewords is required for this assertion.

In detail, let $\omega$ be the average decoding failure in the
weighted sum above, without the factor two. Condition on successful
code generation. The root-mean-square distance from the physical
output to~\eqref{eq:ideal} is at most
$O(n/\sqrt{|\Sigma|})+\sqrt{2\omega}$. Projection onto rejecting
words annihilates $\ket\xi$ and cannot increase distance. Thus the
rejection probability is bounded by the square of this estimate,
plus the probabilities of code generation or preparation failure.
All terms are negligible.

Together with Proposition~\ref{prop:adaptive}, this proves
Theorem~\ref{thm:main} subject to Lemmas~\ref{lem:graph}
and~\ref{lem:code}. The algorithm uses no list enumeration.
Its quantum operations consist of the state preparation, reversible
polynomial-time arithmetic, Fourier transforms, and oracle calls.

\section{A code that supports both proofs}\label{sec:code}

We prove Lemma~\ref{lem:code}. The code has an outer polynomial
evaluation layer, a random linear map at each outer block, and a
permutation of pairs of packets. The same encoder operates on many
columns in parallel. This last feature permits decoding by linear
algebra even though the error pattern is unknown.

\subsection{Construction}

Continue to use $M,p,n,R,\delta$ from~\eqref{eq:params}. Set
\begin{equation}\label{eq:codeparams}
\begin{gathered}
 \eta=\delta/100,\qquad d=M^4,\qquad k=\lceil Rd\rceil,\qquad
 h=M^6,\qquad f=kh,\qquad K_0=\lfloor(1-3\eta)nf\rfloor,\\
 Q=2^{M^{16}},\qquad T=2ndh+1,\qquad
 \Sigma=\F_Q^{dh\times T}.
\end{gathered}
\end{equation}
Thus $d\le k<2d$. A message is a $K_0\times T$ matrix $Z$ over
$\F_Q$. One codeword is a $2ndh\times T$ matrix. Its $i$th pair of
symbols consists of two $dh\times T$ matrices. Let $\gamma\in\F_Q^*$
have order greater than $nf$. We give the encoder for one column.
\begin{enumerate}
\item \emph{Outer code.} Interpret the $K_0$ entries as coefficients of
a polynomial of degree less than $K_0$. Evaluate at
$1,\gamma,\ldots,\gamma^{nf-1}$ and group consecutive evaluations
into $n$ blocks of length $f$. Regard these as left vertices.
\item \emph{Inner codes.} At each left vertex $j$ independently
sample a uniform matrix $B_j\in\F_Q^{f\times 2dh}$. Multiply its
block by $B_j^{\mathsf T}$, obtaining $d$ pairs of packets, each
packet having $h$ entries.
\item \emph{Routing.} Independently sample $d$ uniform perfect matchings
between the $n$ left vertices and $n$ right vertices. Send the $i$th
pair at each left vertex along the $i$th matching. At a right vertex,
concatenate the first packets in matching order, and do the same for
the second packets. Parallel edges are allowed.
\end{enumerate}
Let $G^{\mathsf T}$ denote this linear encoder. Use the same matrices
and matchings for all $T$ columns. The code is
$C=\{G^{\mathsf T}Z:Z\in\F_Q^{K_0\times T}\}$. Reject any sampled
matrix $G$ that lacks full row rank. We bound this rejection probability
below.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\normalsize,
    point/.style={circle,draw,fill=white,inner sep=2.1pt}]
\node[align=center] (poly) at (0,0) {Polynomial\\evaluations};
\node at (3,1.55) {Left blocks};
\node at (7,1.55) {Right symbols};
\foreach \j/\yy in {1/0.9,2/0,3/-0.9}{
 \node[draw,inner sep=4pt] (l\j) at (3,\yy) {$B_{\j}^{\mathsf T}$};
 \node[point] (r\j) at (7,\yy) {};
 \draw[->] (poly.east) -- (l\j.west);
}
\foreach \i/\j in {1/1,2/3,3/2}
 \draw[thick,link] (l\i.east)--(r\j);
\foreach \i/\j in {1/3,2/2,3/1}
 \draw[thick,dashed] (l\i.east)--(r\j);
\node[right] at (7.16,.9) {$(a_1,b_1)$};
\node[right] at (7.16,0) {$(a_2,b_2)$};
\node[right] at (7.16,-.9) {$(a_3,b_3)$};
\end{tikzpicture}
\caption{Two matchings on three vertices, for illustration. Each line
carries a pair of packets. For list recovery, project lists back along
each line. For decoding, undo the routing and use the transposes of
the encoding maps.}\label{fig:code}
\end{figure}

\paragraph{Sampling.}
A field element has $M^{16}$ bits. To fix a representation and
$\gamma$ together, let $s=M^8$, $\mu=M^{12}$ and
$W=\lfloor(1-2\eta)nf\mu\rfloor$, used also below. Choose a uniform
monic binary polynomial of degree $D=M^{16}$. Require that it be
irreducible and divide none of $X^j-1$ for $1\le j\le W$. Take
$\gamma$ to be the residue of $X$. All tests take polynomial time
by modular arithmetic and the finite-field irreducibility test
using successive Frobenius powers and gcds. Indeed, one tests that
$X^{2^D}=X$ modulo the polynomial and excludes factors of degree
at most $D/2$ by taking gcds with $X^{2^j}-X$ for $1\le j\le D/2$.

There are at least $Q/(2D)$ monic irreducibles of degree $D$ for
large $D$, by counting elements outside proper subfields and dividing
by $D$. At most $W(W+1)/(2D)$ such polynomials fail the order test
by degree counting. A trial succeeds with probability at least
$1/(3D)$. Use $10M^{18}$ trials. Generate each permutation by successive
uniform choices without replacement, capping rejection sampling of
each index after $M^2$ trials of success probability at least $1/2$.
Use independent segments of the oracle tape for all choices. Exhaustion
causes rejection with total probability $\exp(-\Omega(M^2))$.
Given successful generation of the field and matchings, the matchings
are exactly uniform and independent of the matrices. We analyze the
matrices before applying the final rank check.

\subsection{What routing guarantees}\label{sec:routing}

Assign a weight $w_i\in\{0,1,2\}$ to each right vertex. Define the
load at a left vertex as the sum of the weights reached by its $d$
edges, counting multiplicity. The two uses of routing are as follows.

\begin{lemma}\label{lem:routing}
Except with probability $6^n\exp(-\Omega(\delta^2 d\eta n))$, every
assignment of sum at least $t_+$ gives load at least $k$ at all but
fewer than $\lceil\eta n\rceil$ left vertices.
For each fixed assignment of sum at most $t_-$, except with probability
$n\exp(-\Omega(\delta^2d))$, all left loads are at most
$(R-\delta/2)d$.
\end{lemma}
\begin{proof}
Fix a high-weight assignment and a set of $m=\lceil\eta n\rceil$
left vertices. Within a matching the weights they see are a sample
without replacement. The $d$ samples are independent across matchings.
The mean per edge is at least $R+\delta$ and $k/d\le R+1/d$.
Hoeffding's comparison for sampling without replacement~\cite{Hoeffding}
bounds the moment generating function of each sample sum by its
with-replacement counterpart. Multiplying these bounds shows that
the probability of average load below $k$ is at most
$\exp(-dm(\delta-1/d)^2/2)$. Union bound over at most $3^n$
assignments and $2^n$ sets. For the second assertion, the $d$ weights
at any one left vertex are independent with mean at most $R-\delta$.
Apply Hoeffding at each vertex and sum over the $n$ choices.
\end{proof}

\subsection{List recovery above the threshold}

At a left vertex the three forms of an outgoing pair of packets are
the first packet, the second packet and their sum. Any choice of $k$
forms using at most two per edge gives $kh=f$ independent scalar
linear functionals on the $2dh$ outgoing entries. Composing them
with $B_j^{\mathsf T}$ gives a uniform $f$-by-$f$ matrix. This matrix
is singular with probability at most $\sum_{i=1}^f Q^{-i}<1/(Q-1)$.
Consequently, except with probability $n2^{3d}/(Q-1)$, every such
selection at every left vertex recovers the full left block. This
also ensures that $G$ has full row rank, since the outer evaluation
map is injective.

\paragraph{From address lists to lists of outer blocks.}
Fix the preceding event and the first guarantee of
Lemma~\ref{lem:routing}. Take arbitrary address lists of size at most
$\ell$. Project each list onto the packet corresponding to a given
incident edge, retaining all $T$ columns. At a left vertex consider
all choices of $k$ forms as above and one projected list entry for
each. The invertible system determines at most one $f$-by-$T$ block
for each choice. This yields at most
\[
 L_0=(3d\ell)^k\le 2^{4M^6}
\]
candidates per left vertex. A word of hit rank at least $t_+$ induces
the right weights $w_i$ in the definition of $r_{\mathcal D}(c)$.
Every left vertex of load at least $k$ provides $k$ such forms.
Thus the outer word agrees with the block lists on at least
$(1-\eta)n$ positions. The lists are used only for counting.

There exists a single $\mathbb F_Q$-linear functional
$\pi:\mathbb F_Q^T\to\mathbb F_Q$ whose rowwise action is injective
on each of the $n$ block lists. A uniform functional identifies any
two distinct blocks with probability at most $1/Q$, and
$nL_0^2/Q<1$. Projecting by this functional commutes with all linear
maps of the encoder. The projected outer word is thus a single
folded polynomial evaluation word. Furthermore, if two qualifying
words have identical projected outer words, their original outer
blocks agree on the intersection of their good positions, of size
at least $(1-2\eta)n$. This gives at least $K_0$ coinciding evaluations
in each column, hence equality of the original words. It suffices to
bound the number of projected words.

\paragraph{Counting the projected words.}
We include the folded Reed--Solomon interpolation argument
\cite{GR,YZ} to make the dependence on $L_0$ explicit. Recall
$s=M^8$, $\mu=M^{12}$ and $W=\lfloor(1-2\eta)nf\mu\rfloor$.
We claim that the following homogeneous constraints admit a nonzero
polynomial $J(X,Y_1,\ldots,Y_s)$ of weighted degree at most $W$,
with weights $1,K_0,\ldots,K_0$. For each projected listed
block $(y_0,\ldots,y_{f-1})$ at position $i$ numbered from zero,
impose multiplicity $\mu$ at all points
\[
 (\gamma^{if+j},y_j,\ldots,y_{j+s-1}),\qquad 0\le j\le f-s .
\]
Multiplicity means that all coefficients of total degree less than
$\mu$ in the translated polynomial vanish. The number of monomials
is at least $W^{s+1}/((s+1)!K_0^s)$ by the volume of the weighted
simplex, rounding each coordinate down. The number of homogeneous
linear constraints is at most
$nfL_0(\mu+s)^{s+1}/(s+1)!$. The former is larger. The ratio is at
least
\[
 \frac{1}{L_0}
 \left(\frac{W}{nf(\mu+s)}\right)^{s+1}
 \left(\frac{nf}{K_0}\right)^s
 \ \ge\ \frac{\exp(\Omega(\eta s))}{L_0}>1,
\]
since $(1-2\eta)/(1-3\eta)\ge 1+\eta$, $s/\mu=o(\eta)$
and $\log L_0=O(M^6)=o(\eta s)$. The rounding of $W$ contributes
only $O(1/(nf\mu))$ to the relative error.

For a qualifying polynomial $P$, substitute
$Y_j=P(\gamma^{j-1}X)$. The resulting univariate polynomial has
degree at most $W$ and at least
$\mu(f-s+1)(1-\eta)n>W$ roots counted with multiplicity, so vanishes
identically. Here each matching block contributes $f-s+1$ distinct
points, the field element has order greater than $W$, and
$s/f\le M^{-2}<\eta$. The substitution preserves multiplicity because
each translated variable vanishes at the designated point.

Let $v$ be the order of $\gamma$. Choose $\beta\in\F_Q^*$ with
$\beta^{(Q-1)/v}=\gamma$, possible by cyclicity. For any root
$\alpha$ of $X^v-\beta$ we have $\alpha^Q=\gamma\alpha$, so its
Frobenius orbit has length $v$. In particular $[\F_Q(\alpha):\F_Q]=v>W$.
No nonzero coefficient of $J$ as a polynomial in the $Y_j$ vanishes
at $\alpha$. In the resulting polynomial substitute $Y_j=Y^{Q^{j-1}}$.
Distinct monomials remain distinct by uniqueness of base-$Q$ digits,
since $W<Q$. This gives a nonzero univariate polynomial of degree
less than $Q^s$. Every qualifying $P$ supplies a root $P(\alpha)$,
because $P(\gamma^{j-1}\alpha)=P(\alpha)^{Q^{j-1}}$. The root determines
$P$ since $\deg P<K_0<v$. Hence the list has size at most
$Q^s=2^{M^{24}}=L$. We never construct this extension field in the protocol.

The probability of returning a code that fails list recovery
is therefore bounded by
\begin{equation}\label{eq:badcode}
 \frac{n2^{3d}}{Q-1}+6^n\exp(-\Omega(\delta^2d\eta n))
 \le\exp(-\Omega(M^{16})).
\end{equation}
Indeed $\delta\ge1000/M$, $d=M^4$, $\eta=\delta/100$ and
$n\ge M^{27}$. The first term also bounds rejection at the rank test.

\subsection{Decoding below the threshold}

Fix $u$ of rank at most $t_-$. In a single column the allowed errors
form a subspace $U\subseteq\F_Q^{2ndh}$ of dimension $w=dh\,r(u)$.
It is spanned by a subset of $3ndh$ known candidate directions.
For every right position and every scalar coordinate these are the
three directions $(1,0),(0,1),(1,1)$, zero elsewhere. The decoder
does not know the subset.

\paragraph{Why many columns help.}
For uniform $e\in S_u$ the $T$ columns are independent uniform
vectors in $U$. They span $U$ except with probability at most
$Q^{w-T}$, by a union bound over the nonzero linear functionals on
$U$. Thus we can recover $GU$ as the column span of $Ge$. To infer
$U$, test each candidate direction $v$ for $Gv\in GU$. There can be
no false positive if $G$ is injective on $U+\mathrm{span}(v)$.
This explains why we need one more dimension than injectivity on
$U$ itself.

\paragraph{Injectivity on the augmented spaces.}
Use the second part of Lemma~\ref{lem:routing} with weights $r(u_i)$.
Fix a routing satisfying its load bound. Undo routing on the allowed
space, optionally augmented by one candidate. The resulting space is
a product $\bigoplus_j U_j$ across left vertices. Indeed each allowed
right-hand direction acts separately on a scalar coordinate of a
single packet pair. A weight-$w_i$ right vertex contributes $h w_i$
dimensions per incident edge. With the possible extra direction,
\[
 t_j:=\dim U_j\le (R-\delta/2)dh+1\le f-\delta dh/3 .
\]
We take probability over independent $B_j$ before conditioning on any
rank event. For a nonzero vector with left blocks $v_j$ and exact
support $J$, the vectors $B_jv_j$ for $j\in J$ are independent uniform
elements of $\F_Q^f$. The remaining syndrome map is the transpose
of the outer evaluation map. Any $f|J|$ selected evaluation positions
give rank $\min(K_0,f|J|)$ by Vandermonde independence. Thus the
probability of zero syndrome for this vector is
$Q^{-\min(K_0,f|J|)}$.

For each $J$ there are at most $Q^{\sum_{j\in J}t_j}$ vectors.
For $f|J|\le K_0$, sum the failure probabilities to obtain at most
\[
 \sum_{r=1}^n\binom nr Q^{-r\delta dh/3}\le 2nQ^{-\delta dh/3}.
\]
For $f|J|>K_0$ the corresponding sum is at most
$2^nQ^{\sum_j t_j-K_0}\le 2^n Q^{-\Omega(\delta nf)}$, since
$3\eta f\le 0.06\delta dh$. Union bound over $U$ and its at most
$3ndh$ augmentations. Together with the routing and spanning bounds,
the total failure probability is $\exp(-\Omega(M^2))$.
Conditioning on the sampler returning a code preserves this estimate.

\paragraph{Algorithm.}
Compute the span of all directions passing the test. On the good
event it equals $U$. Solve the linear system on this subspace for
each syndrome column. Injectivity gives the unique correct answer.
Use a fixed default on inconsistent or nonunique systems. These are
polynomial-size linear algebra operations over $\F_Q$.
This completes the proof of Lemma~\ref{lem:code}.

\section{Encoding a quantum circuit by a set of bit strings}\label{sec:graph}

We prove Lemma~\ref{lem:graph}. In the computational basis define a
graph on bit strings by the off-diagonal entries of
$11m_0I-8\sum_i\cR_i$. Two strings are adjacent if they differ on
one triple. Their edge has weight $3,1,-1$ when they differ on one,
two, or three bits of that triple, respectively. We must select
vertices so that the \emph{induced} graph realizes a circuit energy
test. We cannot choose the edges independently.

The construction first produces a regular signed graph whose vertices
we call endpoints. We then replace each signed edge by a path of
triples, controlling all unwanted adjacencies. To transfer an energy
bound we must control both the energy of a path and the norm of the
state on its internal vertices. A collection of leaves makes these
two calculations compatible.

\subsection{A circuit Hamiltonian and a signed graph}

We give the parameters of the Feynman--Kitaev history-state construction~\cite{KSV}
to keep track of the witness needed in the YES case.
Use constant-arity unitary gates and a final output measurement.
Hardwire the classical input by initial bit flips, so all nonwitness
registers start at zero.
Pad by identity gates so that the number $D\ge 2$ of clock positions is
a power of two. Write $U_1,\ldots,U_{D-1}$ for the gates,
$V_t=U_t\cdots U_1$, and $V_0=I$.
Use a binary clock. Define $H_0$ by its quadratic form on
$\sum_{t=0}^{D-1}|t\rangle V_t z_t$ as follows.
\[
 \langle H_0\rangle =
 \tfrac12\sum_{t=1}^{D-1}\|z_t-z_{t-1}\|^2+
 \sum_{i\text{ clean}}\big\||1\rangle\langle1|_i z_0\big\|^2 .
\]
Here and below a quadratic form need not be evaluated on a unit vector.
The kernel consists of the histories of correctly initialized inputs.
For example, an input $\ket\phi$ with clean workspace gives the history
$D^{-1/2}\sum_t\ket t V_t\ket\phi$.
The gap on its orthogonal complement is at least $1/(6D^2)$.
Indeed, writing $\bar z=D^{-1}\sum_t z_t$ and $Q$ for projection onto
incorrectly initialized inputs, orthogonality gives $\bar z=Q\bar z$.
For $F=\sum_{t=1}^{D-1}\|z_t-z_{t-1}\|^2$ we have
\[
 \sum_t\|z_t-\bar z\|^2\le D^2F,\qquad
 D\|\bar z\|^2\le\sum_t\|Qz_t\|^2
 \le 2D\|Qz_0\|^2+2D^2 F .
\]
Both inequalities follow by summing differences along the clock and
applying Cauchy--Schwarz. Thus $\sum_t\|z_t\|^2$ is at most
$3D^2F+2D\|Qz_0\|^2$, at most $6D^2$ times the displayed energy.

Let $H_{\rm circ}=600D^3 H_0+H_{\rm out}$, where $H_{\rm out}$ checks
rejection at the last time. A normalized YES history has energy at most
$1/(3D)$ and is efficient to prepare from the witness by controlled
prefix computation. In a NO instance the restriction of $H_{\rm out}$
to the kernel of $H_0$ is at least $2/(3D)$. For a unit vector whose
component orthogonal to the kernel has norm $r$, its energy is at least
\[
 \tfrac{2}{3D}(1-r^2)+100D r^2-2r \ \ge\ \tfrac{3}{5D}.
\]
Each propagation term uses the clock and one gate, since the cross term
between times $t-1$ and $t$ uses $V_tV_{t-1}^\dagger=U_t$.
Only $\log_2 D$ clock qubits and constantly many gate wires occur
in a propagation term. Thus the Pauli expansion has polynomially many terms with polynomially
bounded, efficiently approximable coefficients.

\paragraph{From terms to matchings.}
Append a qubit and tensor each Pauli term with $Y$ if the term contains
an odd number of $Y$ factors, and with $I$ otherwise.
On the two $Y$ eigenspaces the resulting Hamiltonian is $H_{\rm circ}$
and $\overline{H_{\rm circ}}$, respectively. Use the $+1$ eigenstate
for the YES history. Write the result as a sum of $m_{\rm P}$
terms $\sum_{j=1}^{m_{\rm P}} h_jP_j$.
Each $P_j$ is a real symmetric signed permutation matrix.
Set $S=1000m_{\rm P}D$ and compute integers $c_j$ at distance at most one from $-S h_j$.
Put
\[
 \begin{gathered}
 B=\sum_j c_jP_j,\qquad d_{0}=\sum_j |c_j|,\qquad
 P=2d_{0}+2S,\\
 u=d_{0}+\tfrac{2S}{5D},\quad v=d_{0}+\tfrac{S}{2D},
 \quad g=v-u,\quad \theta=g/P .
 \end{gathered}
\]
The rounding error in operator norm is at most $m_{\rm P}$.
Set $\Delta=\lceil 10^8(P+4)/\theta^2\rceil$ and form
$B'=B+(\Delta-d_{0})I$, a sum of $\Delta$ signed permutations by using repetitions.
It is positive semidefinite since $\|B\|\le d_{0}$.
Form the bipartite adjacency
\[
 \Gamma_0=\begin{pmatrix}0&B'\\B'&0\end{pmatrix}.
\]
Each side has labels
in $\{0,1\}^\nu$. Append unused label qubits on which all terms act
as identity, with the least padding such that
$\nu\ge 10$ and $\tau=2\nu+4\ge10^4/\theta$. The identity matchings
ensure that both energy thresholds are small compared with the degree. The label padding makes the paths
below long enough to control the cost of a single edge of weight three.

Each color $i\in[\Delta]$ gives a perfect matching taking a left
label $x$ to the right label $y=\pi_i(x)$ with a sign
$\sigma_e\in\{-1,+1\}$, where $e=(x,i)$. Here $x,y$ are vertex
labels, local to this construction. The matching, its inverse and its
sign are efficiently computable. For an endpoint vector $f$, write
\begin{equation}\label{eq:deficit}
 H_{\rm end}(f)=\langle f,(\Delta I-\Gamma_0)f\rangle
  =\sum_{e=(x,i)}
       |f_{\mathrm L,x}-\sigma_e f_{\mathrm R,\pi_i(x)}|^2 .
\end{equation}
Tensor the padded YES history with a uniform side qubit. The resulting
unit vector satisfies
$H_{\rm end}(f)\le d_0+S/(3D)+m_{\rm P}\le u$.
On NO, since $\lambda_{\max}(\Gamma_0)=\|B'\|=\lambda_{\max}(B')$,
\[
 H_{\rm end}(f)\ge
 (d_0+3S/(5D)-m_{\rm P})\|f\|^2\ge v\|f\|^2 .
\]
We have $0<u<v<P$. All sizes so far are polynomial.

\subsection{Representing the signed edges}

Represent an ordinary binary coordinate by a triple with values
$000$ and $110$, so an ordinary bit change has edge weight one.
Use two banks of $2\nu$ ordinary coordinates and one unrestricted
triple for each of the $\Delta$ colors. Write $E(x)$ for the encoding
that represents each bit of $x$ by the pair of ordinary coordinates
$10$ or $01$. The endpoints are $(E(x),0)$ and $(0,E(y))$, with all
color triples zero.

For an edge $e=(x,i)$, activate color $i$ by changing its triple
from $000$ to $110$. Write the $\nu$ ones of $E(y)$ in increasing
pair order, then erase the $\nu$ ones of $E(x)$ in increasing pair
order. Change the color triple immediately after the second and
fourth writes as specified in Table~\ref{tab:paths}. Finally clear it.
Only one triple changes per step. The path has $\tau=2\nu+4$ edges.

\begin{table}[ht]
\centering
\begin{tabular}{@{}ccccccc@{}}
\toprule
Sign & Start & Activate & After write 2 & After write 4 & Clear & Weights\\
\midrule
$+1$ & $000$ & $110$ & $101$ & $011$ & $000$ & $1,1,1,1$\\
$-1$ & $000$ & $110$ & $001$ & $101$ & $000$ & $1,-1,3,1$\\
\bottomrule
\end{tabular}
\caption{The color is visible at every internal vertex. The four
changes of the color triple have sign product $\sigma_e$.
All intervening bank changes have weight one.}\label{tab:paths}
\end{table}

\paragraph{Checking the induced graph.}
Two interior vertices of different colors differ on at least two
triples. For one color, divide each path at the stage when both
banks are complete. Up to and including that stage, vertices on
distinct paths differ in at least two ordinary coordinates of the
left bank. From that stage onward the analogous fact holds on the
right by bijectivity of the matching. A vertex strictly before this
stage and a vertex strictly after it differ on both banks.

Along a single path the ordinary changes are monotone in each bank.
Two or more such changes between vertices force distance at least
two in triples. Any two consecutive changes of the color have at
least two bank changes between them. Thus if exactly one bank
change separates nonconsecutive vertices, their colors also differ
in value. If there are no bank changes, the vertices are consecutive.
An endpoint can be adjacent to an interior vertex only when its banks
match exactly, which occurs at the first or last internal vertex of
an incident path. Distinct endpoints are nonadjacent.

\paragraph{Leaves and membership.}
For an internal vertex at stage $j$ let $D_j\in\{2,4\}$ be the sum
of the absolute weights of its two path edges. Attach
$\Delta(\Delta-D_j)$ leaves, each obtained by setting one more
ordinary coordinate. Use two banks of $\Delta^2$ fresh ordinary
coordinates, one per stage parity, and allow the first
$\Delta(\Delta-D_j)$ slots at that vertex. Distinct leaves using
different slots differ on two coordinates. Two using the same slot
have distinct parents of the same parity, which are nonadjacent.
A leaf is therefore adjacent only to its parent.

The set $A$ consists of exactly the endpoints, internal vertices
and leaves. There are
\[
             m_0=4\nu+\Delta+2\Delta^2
\]
triples. To test membership, first remove a possible leaf marker.
For an internal vertex, read the color and recover the edge from
either complete bank using the matching or its inverse. Reconstruct
its polynomial-length path, check the vertex and then the leaf slot
if present. Endpoints can be checked directly. This yields a classical
polynomial-size membership circuit even though the graph may have
exponentially many vertices.

\subsection{Transferring the energy gap}

Let $\Gamma$ be the induced weighted adjacency on $A$ and
$E(w)=\langle w,(\Delta I-\Gamma)w\rangle$. For a path edge $ab$
write $\sigma_{ab}$ for the sign of its weight. By construction,
\begin{equation}\label{eq:leaves}
 E(w)=\sum_{\text{path edges }ab}|\Gamma_{ab}|
     |w_a-\sigma_{ab}w_b|^2
   +\Delta\sum_{\text{leaves }b}
     |w_b-w_{\mathrm{parent}(b)}/\Delta|^2 .
\end{equation}
Indeed the leaves at an internal vertex contribute $\Delta-D_j$
to its diagonal. The endpoints already have total incident weight
$\Delta$. Let $E_1$ denote the same sum with all absolute path weights
replaced by one, keeping the signs and the leaf penalty. Then
$0\le E_1\le E$.

\paragraph{Extending endpoint values.}
For given endpoint values $f$ let $Jf$ minimize $E_1$ subject to
these values. On each path multiply the amplitude at stage $j$ by
the product of edge signs up to that stage. In these coordinates
the minimizing values interpolate linearly between
$z=f_{\mathrm L,x}$ and $z'=\sigma_e f_{\mathrm R,y}$, by
Cauchy--Schwarz on successive differences. A leaf receives its
parent's amplitude divided by $\Delta$. Every path has at most one
edge of absolute weight three, so
\begin{equation}\label{eq:JE}
 E_1(Jf)=H_{\rm end}(f)/\tau,\qquad
 E(Jf)\le (1+2/\tau)H_{\rm end}(f)/\tau .
\end{equation}

For a unit $f$ and $t=j/\tau$, the squared mass at one internal
vertex, including its leaves, is
\[
 (2-D_j/\Delta)
 \left[(1-t)|z|^2+t|z'|^2-t(1-t)|z-z'|^2\right].
\]
The coefficient is between $2-4/\Delta$ and $2$. The sums of $t$
and of $1-t$ over internal stages each equal $(\tau-1)/2$, and
$\sum_e(|z|^2+|z'|^2)=\Delta$. Summing over stages and paths gives
\begin{align}
 1+(\Delta-2)(\tau-1)-(\tau-1)H_{\rm end}(f)/2
 &\le\|Jf\|^2 \le 1+\Delta(\tau-1)\le\Delta\tau .\label{eq:JN}
\end{align}
For a YES history we deduce
\begin{equation}\label{eq:yesgraph}
 \Delta\tau^2\frac{E(Jf)}{\|Jf\|^2}
 \le \frac{u(1+2/\tau)}
 {1-1/\tau-(2+u/2)/\Delta}\le u+g/8 .
\end{equation}

\paragraph{Excluding low energy away from the endpoints.}
For a unit vector $w$ with endpoints $f$, put $r=w-Jf$. The residual
has zero endpoints. Minimality gives
$E_1(w)=E_1(Jf)+E_1(r)$. Summing differences along each path from
its zero endpoint and using Cauchy--Schwarz bounds the squared
internal mass of $r$ by $\tau^2 E_1(r)$. A leaf amplitude equals its
parent's amplitude divided by $\Delta$ plus a residual paid for in
the leaf penalty. There are at most $\Delta^2$ leaves per parent, so
$\|r\|^2\le(3\tau^2+2/\Delta)E_1(r)$. By homogeneity of
\eqref{eq:JN}, on a NO instance,
\[
 1\le\sqrt{\Delta\tau}\,\|f\|+3\tau\sqrt{E(w)},\qquad
 E(w)\ge v\|f\|^2/\tau .
\]
Eliminating $\|f\|$ yields
\begin{equation}\label{eq:nograph}
 \Delta\tau^2 E(w)\ge
 \frac{v}{(1+3\sqrt{v/\Delta})^2}\ge v-g/8 .
\end{equation}
For the last inequalities of~\eqref{eq:yesgraph} and~\eqref{eq:nograph}
use $u,v\le P$, $\theta=g/P<1$, $1/\tau\le\theta/10^4$,
$(2+u/2)/\Delta\le\theta^2/(2\cdot10^8)$ and
$3\sqrt{v/\Delta}\le3\theta/10^4$.

\subsection{Preparing the extension and fixing the thresholds}

It remains to prepare $Jf$ coherently, since its internal amplitudes
receive contributions from two distinct endpoints. Starting from an
endpoint, give amplitude $1/B_*$ to that endpoint and to every
incident pair of a color and an internal stage. Give amplitude
$1/(\Delta B_*)$ to each of the $\Delta^2$ possible leaf slots of
each pair, where $B_*^2=1+2\Delta(\tau-1)$. This is normalized.
Flag invalid leaf slots as failures.

For each internal target or attached leaf, use a controlled rotation
to multiply its success amplitude by $1-j/\tau$ from the left and
$j/\tau$ from the right, with the product of signs from that side
to the target's parent on the path (the target itself for an internal
vertex). The originating endpoint and all indices can be recovered
from the retained side bit and the target vertex, so uncompute them.
Project the side bit onto $\ket{+}$. The success branch is
$Jf/(\sqrt{2}B_*)$, including the endpoints. Equation~\eqref{eq:JN}
gives success probability greater than $1/10$ for the YES input.

On a unit vector supported on $A$, equation~\eqref{eq:rank} gives
$\langle K\rangle=(11m_0-\Delta+E(w))/(8m_0)$.
Choose the rational thresholds
\[
 a=\frac{11m_0-\Delta+(u+g/4)/(\Delta\tau^2)}{8m_0},
 \qquad
 b=\frac{11m_0-\Delta+(v-g/4)/(\Delta\tau^2)}{8m_0}.
\]
They lie in $[1,1.6]$ and have gap $g/(16m_0\Delta\tau^2)$.
The ideal YES energy has slack at least $g/(64m_0\Delta\tau^2)$.
Approximate the complete preparation within operator norm
$\min(10^{-3},g/(10^4m_0\Delta\tau^2))$ and check membership in $A$
on success to give exact support. The ideal branch has norm at least
$1/\sqrt{10}$, so the normalized state changes by at most $2\sqrt{10}$
times the approximation error. Since $\|K\|\le 2$, this consumes less
than the slack and leaves success probability at least $1/20$.
Only polynomial precision and computation are needed. All estimates
apply to purifications with a reference register. This proves
Lemma~\ref{lem:graph} and completes the proofs of
Theorems~\ref{thm:public} and~\ref{thm:main}.

\section{Extensions and limitations}\label{sec:extensions}

\subsection{Completeness when the instance is chosen after seeing the oracle}\label{sec:salt}
The fixed-instance completeness proof averages over the tables. We
can obtain a simultaneous guarantee over all inputs and witnesses by
randomizing which tables the prover uses. The honest prover samples
$s\leftarrow\{0,1\}^{\lambda+|x|}$ uniformly \emph{after} the input
registers are fixed, includes it with $c$, and uses the prefix
$(1^\lambda,x,s)$ for the tape and all proof tables. The verifier
checks its length and otherwise uses it verbatim. Soundness permits
even maliciously chosen $s$ by Proposition~\ref{prop:adaptive}.

\begin{proposition}
Except with negligible probability over the public oracle, for every
YES instance $x$ and every witness $\rho$ accepted by its original
circuit with probability at least $2/3$, the honest prover with the
required product of copies of $\rho$ succeeds with probability
$1-\negl(\lambda)$ over its fresh randomness and measurements.
The instance and witness may depend on the public oracle.
\end{proposition}
\begin{proof}
Fix $x$, put $m=\lambda+|x|$, and write $S=2^m$. Let $E_s$ be the
acceptance effect of the entire honest procedure and public check
using the domain for $s$, acting on all $b$ input witness qubits.
For BQP take $b=0$. For a random oracle the $E_s$ are independent,
identically distributed positive contractions. Let $\bar E=\E E_s$.
Theorem~\ref{thm:main} bounds $\Tr(\bar E\,\rho^{\otimes B})$ from
below by $1-\negl(\lambda)$ for each eligible fixed witness, where
$B=40p$ is the number of copies. The bound is uniform in the witness.

Set $Z_s=E_s-\bar E$. Each $Z_s$ has norm at most one and mean zero.
For any positive integer $k$,
\[
 \E\Tr\left[\left(S^{-1}\sum_s Z_s\right)^{2k}\right]
 \le 2^b k^{2k} S^{-k}.
\]
To see this, expand the power. Each term with an index appearing
exactly once has mean zero by independence, even for noncommuting
matrices. In all other terms there are at most $k$ distinct indices.
Choose a list of $k$ indices with repetitions allowed and assign
each of the $2k$ positions to a list entry. This gives at most
$S^k k^{2k}$ terms, each with absolute trace at most $2^b$.

Choose $k=b+m^2$. An even trace moment dominates the corresponding
power of the operator norm. Markov's inequality gives
\[
 \Pr\left[\left\|S^{-1}\sum_s E_s-\bar E\right\|>2^{-m/4}\right]
 \le 2^b\left(k^2\,2^{-m/2}\right)^k
 \le 2^{-\Omega(m^3)},
\]
since $b$ is polynomial in $m$. Sum over all $x$ as in
Proposition~\ref{prop:adaptive}. For every remaining oracle the
operator-norm estimate holds simultaneously for all input states.
Apply it to the promised products. The prover uses just one random
$s$ per execution, so the exponential average has no implementation
cost.
\end{proof}

\subsection{Computations with oracle gates}\label{sec:oracle}

There is also a version for a target circuit with standard Boolean XOR
oracle gates. Let $O$ be an arbitrary fixed Boolean function to which
the honest prover has coherent access and the verifier has classical
access. Give the cheating prover even the entire $O$, but keep the
verification tables and public tape independent of $O$.
For an oracle step, the propagation cross term is
\[
 -\tfrac12\big(\ket t\bra{t-1}+\ket{t-1}\bra t\big)\otimes U_O,
 \qquad U_O\ket{y,b}=\ket{y,b\oplus O(y)} ,
\]
with identities on untouched wires. Since $U_O$ is a real symmetric
permutation, expand only the clock factor in Pauli operators. Its
real symmetric expansion has only even numbers of $Y$'s. Every term
is still a signed permutation, and the graph membership algorithm
uses only classical queries to evaluate its matching and inverse.
The history preparation uses the coherent oracle. All coefficients
and size bounds can be chosen independently of $O$.
The proof otherwise applies for each fixed $O$ and each witness
independent of the verification randomness conditional on $O$.

For a variable-input-length random oracle, even the target and proof
oracles may come from the same function. Use verification addresses
longer than the maximum query length of the target circuit.
Condition on all oracle entries up to that length. The preceding
argument then applies to the remaining fresh tables. This gives a
bound on the joint probability of a false statement and acceptance.
It presupposes fresh independent addresses outside the target's
query domain. It does not cover a target with unrestricted access to
the proof tables themselves.

The separation of $\QMA$ from classical interaction relative to a
classical oracle in Cakan~\cite{Cak} concerns an unrestricted prover.
Here the extra verification randomness is independent of the target
oracle and the adversary's queries to it are bounded.

\subsection{What the query bound buys}\label{sec:limits}

\paragraph{False certificates exist.}
One can see the role of the query bound in this very construction.
Fix a NO instance. The set $\mathcal A$ contains, for example, a
repetition of a graph endpoint. Choose any $z_*\in\mathcal A$.
With overwhelming probability the code is generated successfully
and all inner matrices have the independence property of Section~\ref{sec:code}. Every
one of the $3n$ linear projections of a single encoded column onto
a tagged form is then nonzero. Indeed, the polynomial evaluation
map onto any one left block is surjective since $K_0\ge f$, and each
selected packet form on an incident edge has full row rank.

A uniform message column $z$ thus has probability at most $3n/Q<1$
of making any of these $3n$ projections zero. Fix one avoiding all
zeros and write $v=G^{\mathsf T}z$. The $Q^T$ codewords $v y^{\mathsf T}$
for $y\in\mathbb F_Q^T$ use disjoint oracle addresses across different
$y$, since each tagged projection of $v$ is nonzero. Conditional on
the code, their table strings are independent uniform $3n$-bit strings.
The probability that none equals $z_*$ is at most
\[
 (1-2^{-3n})^{Q^T}\le \exp(-Q^T2^{-3n}).
\]
Thus an accepting proof exists with overwhelming probability even on this NO instance. Finding it
within the query budget is precisely what the soundness bound rules out.

\paragraph{A bounded amount of oracle-dependent advice.}
Suppose the adversary starts with an $s$-qubit state $\rho_{\HH}$
depending arbitrarily on the oracle. Charge all correlated registers
to this bound and fix the rest of the strategy independently of $\HH$.
At a fixed oracle the success effect $F_{\HH}$ on this register satisfies
\[
 \Tr(F_{\HH}\rho_{\HH})\le 2^s\Tr(F_{\HH}I/2^s).
\]
Applying Proposition~\ref{prop:adaptive} to the fixed maximally mixed
state proves negligible soundness for $s=o(\lambda^{16})$.
Unrestricted oracle-dependent advice could simply supply an accepting
word on a false instance.

\subsection{The witness convention}\label{sec:witness}
The construction uses $40p$ copies of the original witness.
An equivalent $\QMA$ verifier can instead ask for one larger input
register, allowing entanglement among its parts. We record the precise
guarantee because the two witness conventions differ.

First replace the given circuit by a circuit $V$ with exponentially
small completeness and soundness errors by independent repetition
and a majority test. Its acceptance effect $F$ acts on a single
larger witness register. The effects on separate registers commute,
so the soundness of this amplification also holds for entangled
witnesses by diagonalizing each effect.
Use the whole construction above for $V$. Define $W$ to be the
spectral subspace of $F$ for eigenvalues at least $2/3$ and put
$B=40p$. An auxiliary QMA verification circuit on $B$ registers
has accepting effect $(F^{2\lambda})^{\otimes B}$. To implement one
factor, run $V$ coherently, project on acceptance, undo $V$, and
project the workspace onto its initial zeros. The successful map
on the witness is $F$. Repeat $\lambda$ times and require every
check to pass. In YES the new circuit has an accepting witness
with probability $1-\negl(\lambda)$, using sufficiently many initial
majority repetitions. On the complement of $W^{\otimes B}$ its effect
is at most $(2/3)^{2\lambda}I$. In NO, $W=\{0\}$.

On $W^{\otimes B}$ the prover above succeeds uniformly with negligible
error. To see this, consider the linear successful preparation map
$J$ of Lemma~\ref{lem:graph}, retaining all workspace. Every unit vector in
$W$ succeeds with probability at least $1/20$, with its successful
image supported in $A$. On the image subspace $JW$ the compression
of $K$ (tensored with the workspace identity) is at most $aI$.
Upon conditioning on any sequence of preparation flags, all unused
registers still lie in their respective $W$ spaces. Each subsequent
attempt therefore has conditional success probability at least $1/20$.
Coupling the flags to independent uniforms shows that the number of
successes stochastically dominates a binomial variable with $40p$
trials and parameter $1/20$. The first $p$ successes are supported on $(JW)^{\otimes p}$, with arbitrary
entanglement and extra registers. The upper-tail version of
Lemma~\ref{lem:amplify} follows by compressing $e^{zK}$ to $JW$,
where it is at most $(1+za+O(z^2))I$ for $0<z<1$, and choosing
$z$ a sufficiently small constant times $\delta$. The rest of the
prover analysis only needs this tail bound and independence from
the oracle. If the auxiliary verification accepts a state with
probability $c$, its weight on $W^{\otimes B}$ is at least
$c-(2/3)^{2\lambda}$. The prover's acceptance is at least
$c-\negl(\lambda)$ as well. Indeed, let $E$ be the prover's averaged
accepting effect and $P$ the projection onto $W^{\otimes B}$.
The bound $P(I-E)P\preceq\epsilon P$ for negligible $\epsilon$ implies
$\|(I-P)EP\|\le\sqrt{\epsilon}$ by Cauchy--Schwarz for $I-E$.
Thus $\Tr(E\rho)\ge(1-\epsilon)\Tr(P\rho)-2\sqrt\epsilon$ for any
input $\rho$.
This reformulation still enlarges the original witness. It gives no
procedure for duplicating an unknown input state.

\section{Non-interactive zero knowledge for QMA}\label{sec:nizk}

A reader who sees $c$ can compute $h(c)$. Averaged over fresh tables,
this string has essentially the distribution obtained by measuring
the prover's graph state in the computational basis, by~\eqref{eq:ideal}. In the original
encoding even a single endpoint at time zero can expose bits of the
witness. We change the encoding so that a classical simulator can
sample the measurement outcome. The simulator then picks a uniform
codeword and programs its lookups to return that outcome.

\begin{theorem}[Publicly verifiable NIZK for $\QMA$]\label{thm:nizk}
Every $\QMA$ promise problem has a non-interactive zero-knowledge
argument in the programmable QROM. The proof is classical. The
deterministic polynomial-time verifier uses only classical queries.
The honest quantum polynomial-time prover achieves completeness
$1-\negl(\lambda)$ given polynomially many independent copies of
any witness accepted with probability at least $2/3$. Adaptive
soundness holds as in Proposition~\ref{prop:adaptive}.

There is a randomized classical polynomial-time simulator, given
only $1^\lambda$ and the statement for each proof. An observer making
polynomially many adaptive requests of polynomial length and
polynomially many quantum queries has final states at negligible
trace distance in the real and simulated experiments. This holds
even with unbounded computation between queries.
\end{theorem}

\paragraph{Experiments.}
An observer starts with arbitrary oracle-independent advice. It can
query the oracle in superposition before, between and after its proof
requests. We count queries used to prepare inputs. Each request
supplies a classical YES instance $x$ and the prescribed witness
registers. In the real experiment their joint
marginal is the promised product for that request, conditional on
the oracle and classical history. The observer may retain a
purification. The real prover consumes the registers and returns
a proof. The simulated experiment discards the registers and passes
only $x$ to the simulator. The simulator may overwrite polynomially
many oracle bits before returning its proof. Changes persist, with
the latest assignment to each bit taking precedence. A classical list
of changes defines a coherent oracle by reversible lookup. Only the
simulator has this programming privilege.

\paragraph{Why the graph matters.}
A measured vertex is either an endpoint, a point along a path,
or a leaf. A Bell measurement against a private maximally mixed
register makes each endpoint uniform. At an internal vertex the
amplitudes from the two endpoints interfere, so uniform endpoints
alone do not suffice. We choose the matchings so that the real part
of this interference is determined by one gate angle, one input
check, or the amplified acceptance probability. Only the last
quantity depends on the witness, and it is exponentially close to one.

\subsection{A circuit encoding with predictable transitions}

We first arrange that each matching used in Section~\ref{sec:graph}
has a known real overlap between the two states it connects. This
requires a choice of gates and a choice of clock decomposition.

\paragraph{Amplification.}
Put $m=\lambda+|x|+2$ and $\epsilon=2^{-m}$. Use the standard
Hadamard, $T$ and CNOT gate set. Repeat the original test on
$r=O(m)$ registers and compute majority reversibly, choosing $r$ odd
and large enough that the error is at most $\epsilon^2$ in both
cases. The YES bound follows from Hoeffding's inequality. In the NO
case diagonalize the individual acceptance effects as in
Section~\ref{sec:witness}. Let $F$ denote the amplified acceptance
effect and $\Pi$ its spectral projector for $[1-\epsilon,1]$.
For the promised input $\rho$,
\[
 \Tr\big((I-\Pi)\rho^{\otimes r}\big)
 \le \epsilon^{-1}\Tr\big((I-F)\rho^{\otimes r}\big)\le\epsilon .
\]
Compute the graph and then $p$ from the amplified circuit.
We use $B=40p$ attempts, hence $rB$ original copies. Their weight
outside $\Pi^{\otimes B}$ is at most $B\epsilon$. Projecting onto
this subspace and normalizing changes the joint state, including
any reference, by at most $\sqrt{B\epsilon}$ in trace distance.
This projection is only for the analysis.

\paragraph{Real rotations.}
Up to global phases the gates are products of
$R_P(\gamma)=\exp(i\gamma P)$ for $P\in\{X,Z,Z\otimes Z\}$ on
the appropriate wires. For example, $T$ uses $R_Z(-\pi/8)$,
the Hadamard uses $R_Z(\pi/4)R_X(\pi/4)R_Z(\pi/4)$, and controlled
$Z$ uses $R_{Z_1}(-\pi/4)R_{Z_2}(-\pi/4)R_{Z_1Z_2}(\pi/4)$.
Conjugating controlled $Z$ by a Hadamard on its target gives CNOT.
Add a phase qubit and replace each rotation by
\[
 J_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 S_t=J_0\otimes P_t,\qquad
 U_t=\cos(\gamma_t)I+\sin(\gamma_t)S_t .
\]
Here $S_t$ is a real signed permutation with
$S_t^{\mathsf T}=-S_t$ and $S_t^2=-I$. The honest prover uses the
$+i$ eigenstate of $J_0$. The input penalty leaves the phase qubit
free. Its two eigenspaces implement the amplified circuit and its
complex conjugate, so the NO bound holds on their direct sum.
No further realification is needed.

Let $L_t$ be the isometry from the amplified witness to the work
register at time $t$, including the phase qubit and initialized
workspace. Write $\operatorname{Herm}(M)=(M+M^\dagger)/2$.
Since $L_t=U_t L_{t-1}$, the two transitions obey
\begin{equation}\label{eq:zk-rot}
 \operatorname{Herm}(L_t^\dagger L_{t-1})=\cos(\gamma_t)I,\qquad
 \operatorname{Herm}(L_t^\dagger S_t L_{t-1})=\sin(\gamma_t)I.
\end{equation}
Indeed, $U_t^\dagger S_t=\sin(\gamma_t)I+\cos(\gamma_t)S_t$,
and the skew term vanishes on taking the Hermitian part. These are
operator identities, so they also determine the real cross terms
when the witness is entangled with an external system.

\paragraph{Matchings that respect the clock.}
Use the history Hamiltonian of Section~\ref{sec:graph}. For
$M\in\{I,S_t\}$ keep the propagation terms in the form
\[
 |t\rangle\langle t-1|\otimes M+
 |t-1\rangle\langle t|\otimes M^{\mathsf T}.
\]
Each is a signed permutation on its two clock values and zero
elsewhere. The remaining terms are linear combinations of
$|t\rangle\langle t|\otimes M$ for $M=I$ or a single $Z$.
Write each partial permutation as the average of its extensions by
$+I$ and $-I$ on the other clock values. Thus every color connects
equal or consecutive times. Expanding the clock itself in Paulis
could introduce pairs of distant times whose overlaps are unknown.

\subsection{Hiding the work register}

Let $d$ be the dimension of the work register. Append a private
register of the same dimension in state $I/d$. Conjugate the history
Hamiltonian tensored with identity on this register by the change
of basis $\mathcal B$ that sends Bell states on corresponding pairs
to computational basis states. Leave the clock untouched. The honest
prover applies the same transform to its history and private register,
using a fresh mixed register in each attempt.

The transform consists of CNOTs and Hadamards. It takes each
$M\otimes I$ above to a real signed permutation, since it conjugates
a Pauli to a Pauli and is real. Thus the transformed terms are still
efficiently computable signed matchings. Apply the rounding, identity
matchings, paths and leaves of Section~\ref{sec:graph} to these terms.
Initialize the padding qubits and the side qubit in $\ket{+}$.
Tensoring with identity and changing basis preserve the energy gap.
The number and magnitudes of the coefficients are polynomial, so
all estimates starting with the rounding step apply with the new
parameters.

\paragraph{What a single edge reveals.}
Let $E$ be an external reference, and let $\rho_{WE}$ be the joint
state of one amplified witness and $E$. Write $\rho_E=\Tr_W\rho_{WE}$.
Let $\Omega$ be the endpoint state including $E$, after tracing out
any private purification of $I/d$. An endpoint label $u$ specifies a
clock time $t$, a Bell label $b$, and padding bits. For the color
$i$ taking $u$ to $v=\pi_i(u)$ at time $t'$, let $M_{i,t}$ denote
its signed work operation before the basis change, including the
sign of the rounded coefficient. With $\sigma_e$ the actual edge
sign, the two Bell states satisfy
\[
 (M_{i,t}\otimes I)\ket{\beta_b}=\sigma_e\ket{\beta_{b'}},
 \qquad \ket{\beta_b}=\mathcal B^\dagger\ket b .
\]
Put $h_0=2^{-\nu-1}$, the reciprocal of the number of endpoints.
Writing $\Omega_{a,b}$ for a matrix block on $E$, we have
\begin{align}
 \Omega_{\mathrm L u,\mathrm L u}=\Omega_{\mathrm R v,\mathrm R v}
   &= h_0\rho_E,\nonumber\\
 \sigma_e\operatorname{Herm}(\Omega_{\mathrm L u,\mathrm R v})
   &=h_0\Tr_W\big[(D_{i,t}\otimes I_E)\rho_{WE}\big],
 &D_{i,t}&=\operatorname{Herm}(L_{t'}^\dagger M_{i,t} L_t).
 \label{eq:zk-bell}
\end{align}
To see this, for any operator $A$ on work and $E$, the Bell matrix
element of $A\otimes I/d$ at $\beta_b$ equals
$\Tr_{\rm work}(A)/d^2$. In the off-diagonal block substitute
$\sigma_e\ket{\beta_{b'}}=(M_{i,t}\otimes I)\ket{\beta_b}$ and
apply this identity to $L_t\rho_{WE}L_{t'}^\dagger M_{i,t}$,
suppressing identities on $E$. The clock, side and padding supply
the remaining factors in $h_0$.

For every color and time we can now compute a number
$\beta_{i,t}\in[-1,1]$ satisfying
\begin{equation}\label{eq:zk-beta}
 \|\Pi(D_{i,t}-\beta_{i,t}I)\Pi\|\le 2\epsilon .
\end{equation}
For propagation use the signed cosine or sine
in~\eqref{eq:zk-rot}, also for the reverse transition. The identity
and initialization terms give signed ones. At the final time the
output $Z$ gives $I-2F$ when the accepting bit is one. Substitute
$-I$ for this expression, keeping the coefficient sign. This is the
only approximation in~\eqref{eq:zk-beta}.

\subsection{A classical sampler for the graph measurement}

\begin{lemma}\label{lem:zk-attempt}
On the subspace $\Pi$, the outcome of one preparation attempt,
measured in the vertex basis on success and recorded as $\bot$ on
failure, can be sampled classically from $1^\lambda,x$ alone.
The joint state of this outcome and $E$ is within $O(\epsilon)$
in trace distance of the sample tensored with $\rho_E$.
\end{lemma}
\begin{proof}
Use the exact preparation first. Its successful branch is
$J/(\sqrt{2}B_*)$ on endpoints, where $J$ is the linear extension
of Section~\ref{sec:graph} and $B_*^2=1+2\Delta(\tau-1)$. Define
\[
 w_{i,t}(a)=(1-a)^2+a^2+2a(1-a)\beta_{i,t},\qquad 0\le a\le1 .
\]
Choose $u$ uniformly in $\{0,1\}^\nu$ and read its clock value $t$.
For this $u$ assign weights as follows, ranging over $i\in[\Delta]$
and $1\le j<\tau$ for the paths.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Outcome & Weight per vertex\\
\midrule
Either endpoint $\mathrm L u$ or $\mathrm R u$ & $1$\\
Stage $j$ on the path from $\mathrm L u$ of color $i$
   & $w_{i,t}(j/\tau)$\\
Each valid leaf at that stage & $w_{i,t}(j/\tau)/\Delta^2$\\
\bottomrule
\end{tabular}
\end{center}
Divide every weight by $4B_*^2$ and assign the remaining probability
to $\bot$. The weights are nonnegative. There are only polynomially
many entries for the chosen $u$, and their sum is at most
$2+2\Delta(\tau-1)$ since $w_{i,t}(a)\le1$.

To verify the rule, an internal amplitude at $a=j/\tau$ is, up to a
common sign, the sum of the two endpoint amplitudes with coefficients
$1-a$ and $a\sigma_e$. By~\eqref{eq:zk-bell} the corresponding
subnormalized state on $E$ is
\[
 \frac{h_0}{2B_*^2}\left(
 ((1-a)^2+a^2)\rho_E+
 2a(1-a)\Tr_W[(D_{i,t}\otimes I_E)\rho_{WE}]\right).
\]
A leaf divides this block by $\Delta^2$. Replacing $D_{i,t}$ by
$\beta_{i,t}I$ gives exactly the sampler's probabilities times
$\rho_E$, since $h_0/(2B_*^2)=2^{-\nu}/(4B_*^2)$.
For the error, put $D'=\Pi(D_{i,t}-\beta_{i,t}I)\Pi$. By duality,
\[
 \left\|\Tr_W[(D'\otimes I_E)\rho_{WE}]\right\|_1
 =\max_{\|Y\|\le1}\left|\Tr[(D'\otimes Y)\rho_{WE}]\right|
 \le \|D'\|\le 2\epsilon .
\]
Summing the errors over all labels, stages, colors and leaves
costs $O(\epsilon)$, since the common prefactors sum to at most
one. The failure block is the marginal $\rho_E$ minus the sum of
the successful blocks, so its error satisfies the same bound.
In addition to the precision requirements of Section~\ref{sec:graph},
use total error at most $\epsilon$ per attempt for the preparation and
the classical sampler. Rounding all probabilities down to sufficiently
many bits and adding the residual to $\bot$ suffices for the latter. This proves the lemma.
\end{proof}

In the experiment that measures the vertices, repeat this sampler
$B$ times and keep the first $p$ successes, reporting failure if
there are fewer. On $\Pi^{\otimes B}$ the error is $O(B\epsilon)$
even for entangled inputs. Replace one attempt at a time and include
all unused registers in $E$. The bound includes the success flags,
so we never divide by a small probability of a particular flag
sequence. The honest prover itself keeps the successful vertices
coherent until it has computed a codeword.

\subsection{Proof, verification and simulation}

Use a distinct tag for this protocol. As in Section~\ref{sec:salt},
sample $s\leftarrow\{0,1\}^{\lambda+|x|}$ after receiving the input,
and index the public tape and lookup tables by $(1^\lambda,x,s)$.

\begin{center}
\begin{minipage}{.96\linewidth}
\hrule\vspace{6pt}
\textbf{Real proof.}
Prepare the first $p$ successful graph states from the $B$ attempts
above. Use Section~\ref{sec:honest} to compute and measure $c$.
Return $(s,c)$.

\smallskip
\noindent\textbf{Public check.}
Check the salt length, reconstruct the modified graph and the code,
and accept exactly when $c\in C$ and $h(c)\in A^p$.

\smallskip
\noindent\textbf{Simulation.}
Choose $s$ as in the real proof. Read the code tape and sample $c$
uniformly in $C$ by encoding a uniform message. Run the sampler
of Lemma~\ref{lem:zk-attempt} independently $B$ times and concatenate
the first $p$ successful vertices into $z$. Set the $3n$ lookup bits
for $c$ to $z$ and return $(s,c)$.

\smallskip
\noindent Both algorithms return $\bot$ on code generation failure
or too few successes. The verifier rejects $\bot$ and malformed proofs.
\vspace{5pt}\hrule
\end{minipage}
\end{center}

\paragraph{Completeness and soundness.}
The amplified promise and the energy estimates give
Lemma~\ref{lem:graph} for the modified graph. The proof of
Proposition~\ref{prop:adaptive} therefore applies unchanged, even to
a dishonest choice of $s$. Completeness for product witnesses follows
from Sections~\ref{sec:honest} and~\ref{sec:salt}. We will use that
the Fourier tail estimate also holds on $\Pi^{\otimes B}$. Indeed,
the argument of Section~\ref{sec:witness} applies since every vector
in $\Pi$ has acceptance at least $1-\epsilon$. Retain all private
workspace, including a purification of the mixed register, in the
successful preparation map. Its image on $\Pi$ has compressed energy
at most $aI$. Conditional on the flags, the retained states lie in the
tensor power of this image. Thus the same exponential-moment bound
controls their total rank even if they are entangled.

\paragraph{The joint law on a fresh oracle.}
First suppose the tape and tables for this proof are independent of
the input and the observer's state. Project the input onto
$\Pi^{\otimes B}$ for the analysis. Condition on any flag sequence
with at least $p$ successes and on successful code generation.
Let $\omega_z$ be the subnormalized state of $E$
when measuring the retained graph registers gives $z$, tracing out
the prover's private registers. Fix a sampled code $C$ and denote the
uniform law of the lookup tables $h$ by $\mu$. In the ideal vector
of~\eqref{eq:ideal}, the joint block for tables $h$ and measured
codeword $c\in C$ is
\begin{equation}\label{eq:zk-plant}
 \mu(h)\,\frac{2^{3n}}{|C|}\,\omega_{h(c)} .
\end{equation}
The physical experiment is negligibly close to this law
\emph{averaged over codes and tables}. Indeed, write $\eta$ for its
purified output vector and $\xi$ for~\eqref{eq:ideal}. By
Cauchy--Schwarz,
\[
 \E\big\|\ket\eta\bra\eta-\ket\xi\bra\xi\big\|_1
 \le \big(\E\|\eta-\xi\|^2\big)^{1/2}
      \big(\E(\|\eta\|+\|\xi\|)^2\big)^{1/2}.
\]
The first factor is negligible by Section~\ref{sec:honest}.
The second is at most two since $\E\|\xi\|^2=1$. Measuring $c$ and
tracing out private registers can only decrease the distance.

For a fixed $c$ the $3n$ addresses are distinct by their tags. Hence
$\Pr_h[h(c)=z]=2^{-3n}$. Equation~\eqref{eq:zk-plant} is exactly
the law of measuring $z$ first, choosing $c$ uniformly, then drawing
the tables conditional on $h(c)=z$. Overwriting the indicated bits
of otherwise uniform tables implements this conditional draw.
This identity concerns the joint law. Renormalizing $\xi$ separately
for each $h$ would change it.

Average over preparation flags and include failure outcomes. The
conditional draw is a channel on the measured vertex string, so
replacing that measurement by our classical sampler costs at most
$O(B\epsilon)$ on $\Pi^{\otimes B}$. Including the initial projection
costs at most $2\sqrt{B\epsilon}$ more by the triangle inequality.
The resulting state is exactly the simulated view up to the stated
errors, including the reference and the oracle available afterwards.

\paragraph{Prior queries and adaptive statements.}
We give a direct argument for the salt. Grilo et al.~\cite{GHHM}
give general bounds for adaptive reprogramming. Compare experiments with a
real prefix of proof requests and a simulated suffix, shortening
the real prefix one request at a time. At the request under comparison
the preceding execution is real, so the witness promise holds there.
Let $q_0$ count all preceding queries, including those of prior provers.

Write $s=(a,b)$ with $|a|=\lambda$. For the analysis, replace the
entire oracle slice with salt prefix $a$ by fresh independent bits at
this request, for this and all subsequent operations. The slice
includes the tape and tables for every statement with this prefix.
The change in trace distance is at most $2q_0 2^{-\lambda/2}$.
To see this, couple the two runs using the same future oracle.
In one run the prefix computation used this oracle, and in the other
it used an independent copy on the selected slice. The future oracle
is uniform in both runs. If $p_j(a)$ denotes the query weight on
that slice in the unchanged prefix at query $j$, telescoping the
query unitaries costs at most $2\sum_{j=1}^{q_0}\sqrt{p_j(a)}$ in
Euclidean norm. Purify measurements and pad unused queries if needed.
The prefix in the unchanged run is independent of $a$, and the slices
are disjoint. Averaging over $a$ gives the bound. It holds jointly
with $a$ and the future oracle, hence also after the continuation.

Apply this replacement on both sides of the comparison. In the
refreshed experiments the past, including the choice of $x$ and the
witness, is unchanged in distribution and independent of the new
slice. In particular, the witness promise is used for the original
prefix, before any refresh. The fresh-oracle argument now applies. Undoing the replacement
on the simulated side gives a total loss per request of at most
$4q_0 2^{-\lambda/2}+\negl(\lambda)$. Summing over polynomially many
requests proves Theorem~\ref{thm:nizk}. The simulator itself changes
only the $3n$ bits specified in the protocol.

\section*{AI methodology}
This research draft was generated with ChatGPT, credited here as
Astra 6.3, in response to prompts from Kabir Tomer and Dakshita Khurana. AI was used throughout to develop the construction, derive
and check the proofs, compare related work, and write the manuscript.
The mathematical claims remain subject to independent verification.

\section*{Acknowledgments}
DK and KT were supported in part by AFOSR, NSF
CNS-2247727 and a Google Research Scholar award. This material is based upon work
supported by the Air Force Office of Scientific Research under award numbers FA9550-23-1-0543 and FA9550-26-1-B338. 

\clearpage
\phantomsection

\end{document}